\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,55,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Packing Reciprocal Rectangles and Harmonic Squares from Index 300 Million},pdfauthor={Junru Li}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\DD}{\mathcal D}
\newcommand{\one}{\mathrm{1}}
\newcommand{\fp}{F_{\rm P}}
\newcommand{\fe}{F_{\rm E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\del}{\delta}
\newcommand{\scal}{\mathcal L}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\title{\vspace{-1\baselineskip}Packing Reciprocal Rectangles and Harmonic Squares\\ from Index $3\cdot10^8$}
\author{Junru Li\thanks{This work was primarily generated by GPT-6.3 Astra. The author understands the research questions and the results but does not understand the intermediate steps of the proofs.}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $N\ge3\cdot10^8$. For each $n\ge N$, choose both side lengths
independently in $\left[1/(n+1),1/n\right]$. We give a
deterministic, computer-assisted construction packing the tiles in any
rectangle of equal area and aspect ratio at most $100N/(3\cdot10^8)$.
The construction also permits countably many containers
of total semiperimeter at most $0.000585$.
For $N\ge10^{100}$ and total semiperimeter at most $0.000025$,
we allow errors of $n^{-13/10}$ in each side relative to $1/(n+1)$. A continuation theorem for
prescribed gaps leads to a bound on the harmonic weight of gaps that
can be left untouched until the transition. Independently of
the construction, a slicing inequality gives a necessary condition for
a prefix to extend to a packing in the unit square. The case starting
at $1$ remains open here.
\end{abstract}

\section{The Packing Theorem}
Meir and Moser~\cite{MM} asked whether the rectangles of sides $1/n$
and $1/(n+1)$, $n\ge1$, fit in the unit square. Their areas sum to one.
The rectangles with indices $n\ge m$ form the \emph{tail} starting
at $m$. Their areas sum to $1/m$.
Jiang~\cite[Theorem~1.1 and \S13]{Jiang} packed this tail into a
square of area $1/m$ for every $m\ge10^{1000}$. We lower this sufficient
threshold to $3\cdot10^8$ even when the two side lengths vary independently.
We allow quarter turns and require disjoint interiors. A rectangle of sides $w,l>0$ has semiperimeter $w+l$.
\begin{theorem}\label{thm:main}
Let $N$ be an integer with $N\ge N_0=300\,000\,000$. For every $n\ge N$, choose
\[
  \frac1{n+1}\le w_n,r_n\le\frac1n,\qquad
  R_n=[0,w_n]\times[0,r_n],\qquad A_j=\sum_{n\ge j}w_nr_n .
\]
Any finite or countable family of rectangular containers of total area
$A_N$ and total semiperimeter at most $0.000585$ admits a packing of all
$R_n$, $n\ge N$. Each tile lies in one container. The containers may be separate boxes or plane rectangles with
disjoint interiors. The packing covers them up to a set of area zero.
\end{theorem}

\begin{corollary}\label{cor:aspect}
A single rectangle of area $A_N$ and aspect ratio at most
$100N/N_0$ suffices. In particular every aspect ratio up to $100$ is
allowed throughout the range of the theorem.
\end{corollary}
\begin{proof}
For $j\ge N$, compare $(n+1)^{-2}\le w_nr_n\le n^{-2}$ with integrals to obtain
\begin{equation}\label{eq:tail}
 \frac1{j+1}\le A_j\le\frac{1+1/j}{j}\le\frac Cj,
 \qquad C=1.000000004.
\end{equation}
The squared semiperimeter is $A_N(a+2+1/a)$, increasing in the
aspect ratio $a\ge1$. At $a=100N/N_0$ it is at most
$C(100+2+1/100)/N_0<(0.000585)^2$.
\end{proof}

\newpage
\begin{corollary}[Reciprocal Rectangles and Harmonic Squares]\label{cor:squares}
For $N\ge N_0$ the following families each pack into every rectangle
of the stated area and aspect ratio at most $100N/N_0$.
\begin{enumerate}
\item The rectangles of sides $1/n$ and $1/(n+1)$ have area sum $1/N$.
\item The harmonic squares of side $1/n$ have area sum $\sum_{n\ge N}1/n^2$.
\item For any choices of $w_n\in[1/(n+1),1/n]$, the rectangles of
height $1/(n(n+1)w_n)$ have area sum $1/N$. In particular any subset
of the reciprocal rectangles can be replaced by squares of side
$1/\sqrt{n(n+1)}$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first and third sums telescope since $1/(n(n+1))=1/n-1/(n+1)$. In the third case the map
$w\mapsto1/(n(n+1)w)$ exchanges the two endpoints of the allowed
interval. Apply Corollary~\ref{cor:aspect} in each case.
\end{proof}

For reciprocal rectangles the order of growth of the aspect ratio
in Corollary~\ref{cor:aspect} is sharp. A container of area $1/N$
and aspect ratio $a$ has short side $1/\sqrt{Na}$. To accommodate the
first tile we must have $1/\sqrt{Na}\ge1/(N+1)$, or $a\le(N+1)^2/N$.

For comparison, consider squares of side $n^{-t}$ starting at $n=1$.
Chalcraft~\cite{Chalcraft} packed them into a square of equal area
for $t=3/5$. W\"astlund~\cite{Wastlund} used finitely many square
boxes of the same total area for $1/2<t<2/3$. Januszewski and
Zielonka~\cite{JZ} used one rectangular container of equal area for
$1/2<t\le2/3$.

If we may start later, the range of exponents is wider.
For $1/2<t<1$, Tao~\cite[Theorem~1.1]{Tao} proved that every sufficiently
late tail of squares of side $n^{-t}$ packs into a square of equal area.
Sono~\cite[Theorem~1.1]{Sono} extended this result to $f(n)^{-t}$ under
hypotheses on $f$. The condition $t<1$ in both theorems excludes harmonic squares.
Corollary~\ref{cor:squares} treats the endpoint $t=1$ for $f(n)=n$.

\subsection{Where the Estimates Enter}
Place the tiles side by side along the upper edge of a strip of
height $H$. Below tile $n$ there remains a rectangle of width
$w_n$ and height $g_n=H-r_n$. We call this a principal gap.
In the first stage we save any unused strip at the right end of a
row as a separate container. In the later stages of the main construction
we split each such strip into two endpoint gaps.
We follow Slack-Pack~\cite{KLS} in deliberately leaving room for smaller tiles. The distinction between principal
and endpoint gaps, the recursive splitting of row ends, and the
permanent record of demand follow Jiang~\cite[\S\S1--4]{Jiang}.

The difficulty is that many gaps of nearly equal height compete for
the same tile indices. Jiang uses random quotas and permutations,
then passes from finite packings to an infinite one by compactness.
We group gaps that can use the same range of tile indices.
Each group needs a certain number of tiles before they become too
small for our rule. We divide these demands into requests for single tiles.
We also include requests for tiles in new rows. At each index we
meet the available request with the earliest deadline. We will make this rule precise in
Section~\ref{sec:schedule}. Once placed, a tile never moves.

We first place the tiles with indices $N,\ldots,m-1$, where
$m=350N$. In this first stage a packet is a block of consecutive rows of the same height. By varying the packet lengths we control the distribution
of the gaps left at $m$. We must then check that the requests confined to any interval of
indices do not outnumber the indices in that interval. We work in short blocks of indices called epochs. In each epoch we fill some of the gaps and cut fresh strips for the
other tiles. In these strips we separate the possible heights of
the new gaps into bands.
Section~\ref{sec:count} shows that at most one band per epoch can contribute to
a given test interval. In Section~\ref{sec:endpoints} we bound the contribution
of a tree of row ends by a finite recurrence. The rows filling the two endpoint gaps are the children of the
original row.
Heights decrease along each branch. Thus only trees whose first
row has height at least $y$ can produce an endpoint gap of height $y$.
This observation sharpens the estimate near the transition.

Section~\ref{sec:finish} combines the estimates to prove
Theorem~\ref{thm:main}. Sections~\ref{sec:prescribed} and~\ref{sec:bridge}
give criteria for continuing a packing with prescribed gaps.
Section~\ref{sec:obstruction} bounds the scope of one such criterion.
The slicing inequality in Section~\ref{sec:slices} applies even with
rotations. Section~\ref{sec:remaining} explains why fitting a long
prefix and packing the remaining tail are still separate problems.
Section~\ref{sec:verification} describes the numerical checks.
Appendix~\ref{sec:robust} allows larger perturbations of both side lengths.

\subsection{Notation and Scales}
For Sections~\ref{sec:first}--\ref{sec:finish} let
\begin{align*}
 m&=350N\ge M=105\,000\,000\,000, & \del&=0.000315,\\
 p&=1.37,\quad \beta=p-1=0.37, & d&=2-p=0.63,\quad \rho=2-p^2=0.1231,\\
 \eps(x)&=\del(x/m)^{-\beta},&
 D(x)&=\frac{\eps(x)}x,\qquad \scal(x)=x\eps(x).
\end{align*}
Thus $D(x)=\sigma x^{-p}$ with $\sigma=\del m^\beta$.
Here $D(x)$ is the scale of the space we leave below tile $x$.
Relative to the side length $1/x$ this space has height of order
$\eps(x)$. Since $1/x-1/(x+1)$ is of order $x^{-2}$, a change in
height of $D(x)$ corresponds to about $x^2D(x)=\scal(x)$ consecutive
indices. Lemma~\ref{lem:common} makes this estimate precise.
Put $Y=1/D(m)=m/\del$. A gap of height $D(m)$ will call for tiles
with indices close to $Y$.
We interpret every terminating decimal in the proof as an exact rational number.

When we fill an existing gap, we use it as a row, called an
\emph{inherited row}. Its height $H$ is fixed. A tile can be too tall
to fit, or so short that it leaves too much space below it.
For an integer $x\ge m$, we allow tile $x$ in this row if the gap
below it has height between $D(x)$ and $2D(x)$. Thus $H$ must lie in the window
\begin{equation}\label{eq:windows}
 I_x=[r_x+D(x),r_x+2D(x)].
\end{equation}
Two successive tiles can have the same height. The bounds on the
two sides in Theorem~\ref{thm:main} give, for $i<j$,
\begin{equation}\label{eq:diff}
 \frac{j-i-1}{(i+1)j}\le r_i-r_j\le\frac{j-i+1}{i(j+1)}.
\end{equation}
Both endpoints of $I_x$ strictly decrease, and $H\in I_x$ implies
$1<xH\le X=1.00063$. Here and below we use
\begin{equation}\label{eq:small}
 \nu=\frac1{M\del}<3.024\cdot10^{-8},\qquad
 h_*=\frac1{M\del^{1+p}}<0.001896 .
\end{equation}
In particular $1/\scal(x)\le\nu$ for $x\ge m$. For positive $z$ we shall use the scaling relations
\[
 \frac1{z\eps(z)^{1+p}}\le h_*(z/m)^{-\rho},
 \qquad \eps(1/D(z))=\eps(z)^p.
\]
For a rectangle of long side $W$ and short side $H$ define its
shape parameter to be $W\eps(1/H)/H=\sigma WH^{-d}$.
A bound of $0.179$ on this parameter controls the width left at
the end of an inherited row.

\section{The First Stage}\label{sec:first}
We first place the tiles with $N\le n<m$ in order. We need two
estimates. A bound on the area of the gaps ensures that we have room
to finish this stage. A bound on their total width in each height
interval $I_x$ lets us start the next stage.
The function $f$ below gives the gap height under the first tile
of a packet, and $\eta$ determines when to start the next packet.
Set $t=1.257$ and
\[
 f(b)=D(m)(m/b)^t,\qquad
 \eta(b)=0.99995-\frac{1.003}{b^{3/2}f(b)}.
\]
Initially all containers are available. Each packet starts with the
first unused tile, say tile $b$, and all its rows have height
$H_b=r_b+f(b)$. For the first packet we take $b=N$.
For each row choose an available rectangle of short side $w>1.002/N$.
Cut a strip of height $H_b$ across this side and place consecutive
tiles in it until the next tile would exceed the available width or
we reach index $m$. Retain the rest of the rectangle for later cuts.
Set aside the gaps below the tiles and any nonempty row end.
Start the next packet when a row first begins at or beyond
$b+\lceil\eta(b)b^2f(b)\rceil$. Stop once tile $m-1$ has been placed.
\begin{lemma}\label{lem:packet}
A packet starting at $b$ contains fewer than $0.99995 b^2 f(b)$
tiles. For each index in the packet,
\[
 n+1\le1.00143b,\quad f(b)\le g_n<2f(b)<1/m,\quad
 w_n\eps(1/g_n)/g_n<0.172 .
\]
On every prefix of a packet, the sum of the gap heights is at most
$1.503$ times the sum of $f(n)$.
\end{lemma}
\begin{proof}
With $u=b/m\in[1/350,1]$ one has
\begin{align*}
 bf(b)&=\del u^{1-t}<0.00142, &
 mf(b)&=\del u^{-t}<0.497,\\
 b^{3/2}f(b)&=\sqrt m\,\del u^{3/2-t}>24.58,&
 \sigma b^{-1} f(b)^{-d}&=\del^\beta u^{td-1}<0.172 .
\end{align*}
In particular $b^2f(b)>400\,000$, $\eta(b)>0.959$, and
$1/b<H_b<1.002/N$. A row starting at $i$ has $i<1.00143b$ and
$w\le\sqrt{A_i}\le C/\sqrt b$. This uses the area of all remaining
tiles, including the part reserved for the gaps. If the row takes $k$
tiles, $k/(i+k)\le w$, so
\[
 k\le\frac{1.00143C}{1-C/\sqrt b}\sqrt b<1.002\sqrt b.
\]
The packet length is at most $\eta(b)b^2f(b)+1+1.002\sqrt b$,
which proves the first claim. For $n=b+j$ use \eqref{eq:diff} to get
\[
 f(b)\le g_n=f(b)+r_b-r_n\le f(b)+(j+1)/b^2 .
\]
Since $w_n\ge1/m$, the gap has short side $g_n$ and the asserted shape.
The average of $j+1$ over a prefix of length $\ell$ is $(\ell+1)/2$.
The bound on the mean follows from
$(1+0.99995/2+1/800000)1.00143^t<1.503$.
\end{proof}

\begin{lemma}\label{lem:available}
A suitable rectangle exists at every cut of the first stage.
At the end of this stage the remaining rectangles and the nonempty
row ends, henceforth called primary rectangles, have total
semiperimeter at most $0.001174$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:packet} every prefix has
$\sum g_n\le1.503\sum f(n)$. Summation by parts with the decreasing
weights $1/n$ gives
\begin{equation}\label{eq:first-area}
 \sum w_ng_n\le1.503\sum_{n\ge N} f(n)/n
 \le1.503 f(N)(1/N+1/t)<0.595/m.
\end{equation}
The sum on the left is over gaps made so far.
Let $S_0\le0.000585$ be the initial semiperimeter and $J$ the sum
of the heights of rows already cut. A cut reduces the body
semiperimeter by exactly its height. Before a new row each previous
end has width less than the next tile would have required, hence
less than its own row height. If no remaining body has short side
greater than $1.002/N$, the area of the bodies and the ends is at most
\[
 (1.002/N)(S_0-J)+(1.002/N)J=1.002S_0/N .
\]
Together with \eqref{eq:first-area} this is insufficient for the
unplaced area, since
$0.595+1.002\cdot350 S_0<1/(1+1/M)\le mA_m$.
This contradiction proves that the next strip can always be cut.

Returning each nonempty end adds its height and its width to the
primary semiperimeter. An empty end adds nothing. The width of the last
strip is at most $\sqrt{1.00143 C/m}$ since its final index is $m-1$.
All other end widths sum to at most $S_0$. The total is therefore
at most $2S_0+\sqrt{1.00143 C/m}<0.001174$.
\end{proof}

\subsection{The Height Distribution of the First Gaps}
We now estimate the total width of the gaps below tiles in each
height interval. The row ends have already been included in the
primary rectangles. For $y\ge1$ let
\begin{align}
 u(y)&=\max\{1/350,(\del y/X)^{1/t}\},\notag\\
 \B(y)&=\frac{1.00143^2+2X^p h_* u(y)^{pt-2}}
 {t\left(0.99995-1.003/(\sqrt M\,\del u(y)^{3/2-t})\right)} .
 \label{eq:B}
\end{align}
The function $\B$ is nonincreasing. Denote by $G(x)$ the sum of
the widths of the first-stage gaps with heights in $I_x$. Write
$v=Y/x$ and $s_+=\max(s,0)$.

\begin{lemma}\label{lem:G}
With $J_*=1.00143^t$,
\begin{equation}\label{eq:initial}
 \frac{G(x)}{\eps(x)}
 \le\B(x/m)\big(J_*\min(v,2)-1/X\big)_+ .
\end{equation}
For $x>Y/2$ the right side is at most $0.002+0.812(v-1)_+$.
\end{lemma}
\begin{proof}
Write $c=m^tf(m)$, so $f(b)=cb^{-t}$. For any contributing packet $1<xg_n\le X$
implies
\[
  (cx/X)^{1/t}\le b\le\min\{m,(2cx)^{1/t}\},\qquad b/m\ge u(x/m).
\]
By \eqref{eq:diff} at most $1.00143^2 b^2D(x)+2$ indices contribute.
Indeed, if at least two indices contribute, the extreme ones $i<j$ have
$r_i-r_j\le D(x)$. By \eqref{eq:diff} their distance is at most
$1+(i+1)jD(x)$, and the number of indices from $i$ through $j$ is
one more than this distance. Also
\[
 b^2D(x)\ge b^2\sigma(f(b)/X)^p
  =m\del^{1+p}(b/m)^{2-pt}/X^p .
\]
Hence this packet contributes width at most $bD(x)$ times the
numerator in \eqref{eq:B}.

The intervals $[b,b+\eta(b)b^2f(b))$ are disjoint, even when the
last packet is truncated. On each such interval the integral of
$1/(z f(z))$ is at least $\eta(b)b$, by monotonicity.
The packet coefficient $\eta(b)$ is at least the parenthesized
quantity in the denominator of \eqref{eq:B}. Integrate
$z^{t-1}/c$ from the lower bound on $b$ to $1.00143$ times its
upper bound. Since $D(x)/\eps(x)=1/x$ and $m^t/c=Y$, this gives
\eqref{eq:initial}, with zero used when the range is empty.
Finally $\B(1/(2\del))J_*<0.812$ and
$\B(1/(2\del))(J_*-1/X)<0.002$.
\end{proof}

\section{Scheduling the Remaining Tiles}\label{sec:schedule}
The free rectangles have total area $A_m$. We use local coordinates
in each rectangle. A \emph{main row} occupies a strip cut from a primary
rectangle. An \emph{inherited row} occupies a previously created gap.
In either case the tiles leave principal gaps below them, and we split
the unused width into two endpoint gaps as in Figure~\ref{fig:row}.
We keep a list of all gaps ever created. Once a gap is filled, we
still count it when estimating how many indices have been assigned.
When computing the free area we count only unfilled gaps.

Fix an index $x$. All recorded gaps whose short sides lie in $I_x$
can compete for tile $x$. A row of width $W$ needs about $xW$ such
tiles, since each has width close to $1/x$. We therefore sum the
widths of these gaps.
Let $\fp(x),\fe(x)$ be the sums of the long sides of the principal
and endpoint gaps made after the first stage whose short sides lie
in $I_x$. Put $F(x)=G(x)+\fp(x)+\fe(x)$. The invariant is
\begin{equation}\label{eq:inv}
 \frac{F(x)}{\eps(x)}\le
 \begin{cases}
 0.910 & m\le x\le1035m,\\
 0.9835 & x>1035m .
 \end{cases}
\end{equation}
We will prove that this bound continues to hold after every row.
To see why the denominator is $\eps(x)$, recall that the number
of nearby indices is of order $\scal(x)=x\eps(x)$. Dividing the
estimated demand $xF(x)$ by this number gives $F(x)/\eps(x)$.
The estimates below turn this comparison into a bound on the
fraction of each index allocated to gaps.

In this section we construct a schedule for a fixed finite record
satisfying \eqref{eq:inv}. Each recorded gap has short side $H\le1/m$,
long side $W$ and shape parameter at most $0.179$.
Section~\ref{sec:finish} proves that these hypotheses persist.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.94cm,font=\small]
  \foreach \x/\y/\z/\n in {0/0.38/2.18/1,2.18/0.44/4.29/2,4.29/0.50/6.34/3,6.34/0.57/8.32/4} {
    \fill[ink!12] (\x,0) rectangle (\z,\y);
    \draw[thin] (\x,0) rectangle (\z,\y);
    \draw[thin] (\x,\y) rectangle (\z,2.55);
    \node at ({(\x+\z)/2},1.52) {$R_{n_{\n}}$};
    \node[font=\footnotesize] at ({(\x+\z)/2},{\y/2}) {$g_{n_{\n}}$};
  }
  \fill[ink!18] (8.32,0) rectangle (8.99,2.55);
  \fill[ink!28] (8.99,0) rectangle (10.13,2.55);
  \draw[thin] (8.32,0) rectangle (10.13,2.55);
  \draw[thin] (8.99,0)--(8.99,2.55);
  \draw[semithick] (0,0) rectangle (10.13,2.55);
  \node[rotate=90] at (8.655,1.275) {$\lambda e$};
  \node[rotate=90] at (9.56,1.275) {$(1-\lambda)e$};
  \draw[<->] (-.25,0)--node[left]{$H$}(-.25,2.55);
  \draw[<->] (8.32,2.80)--node[above]{$e$}(10.13,2.80);
  \draw[<->] (0,2.80)--node[above]{$w_{n_1}$}(2.18,2.80);
  \draw[<->] (0,-.24)--node[below]{$W$}(10.13,-.24);
\end{tikzpicture}
\caption{The principal gaps lie below the tiles. Each of the two
gaps on the right becomes a row of width $H$ after a quarter turn.
Vertical clearances are exaggerated.}\label{fig:row}
\end{figure}

\subsection{Groups with Common Windows}
A gap of height $H$ calls for a tile with index close to $1/H$.
We therefore group gaps by their inverse heights $s=1/H$. Starting at $m$,
partition the half-line into successive epochs $[U,V)$ with
$V=U+\lfloor0.008U\rfloor$. Partition each into intervals beginning
at $z$, of length $\lfloor c_z\scal(z)\rfloor$, shortening the last
one if necessary, where
\[
 c_z=\begin{cases}0.038&z<1024m,\\0.011&z\ge1024m.\end{cases}
\]
Write $\mathcal S_z=[z,z')$, where
$z'=\min\{V,z+\lfloor c_z\scal(z)\rfloor\}$. These intervals
partition $[m,\infty)$. A gap belongs to group $z$ if $1/H\in\mathcal S_z$.
Let $A(z)$ be the set of integers $n\ge m$ for which $1/s\in I_n$
for every real $s\in\mathcal S_z$, and put $L_z=\#A(z)$.
Thus every index in $A(z)$ works for every gap of the group.

\begin{lemma}\label{lem:common}
The set $A(z)$ is consecutive. Every $n\in A(z)$ satisfies
$z\le s<n\le1.00065z$ for all $s$ in the interval, and
\[
 L_z\ge0.961\scal(z),\qquad
 L_z\ge0.9889\scal(z)\quad(z\ge1024m).
\]
For a single $s\ge m$, at least $0.9993\scal(s)$ integers in
$(s,1.00065s]$ satisfy $1/s\in I_n$.
\end{lemma}
\begin{proof}
The monotone endpoints of \eqref{eq:windows} give consecutiveness.
The location bound uses $1<nH\le X$ and
$s\le(1+c_z\eps(z))z\le1.000012 z$.
Put $q=\eps(z)$. Every integer in
\[
 [z+(1+c_z+a)\scal(z),\ z+(2-b)\scal(z)]
\]
is eligible with $(a,b)=(0.0001,0.0005)$.
Indeed $n/s\ge(1+(1+c_z+a)q)/(1+c_z q)\ge1+q$ since
$a\ge c_z q$. For the other endpoint,
\[
 nr_n+2\eps(n)\ge 1-1/z+2q(1-2\beta q)
 \ge1+(2-b)q\ge n/s ,
\]
since $4\beta q+\nu\le b$. For $z\ge1024m$ one has
$q<0.0000243$ and one can use $(0.00002,0.00005)$ instead.
The resulting count is at least $(1-c_z-a-b-\nu)\scal(z)$.
Use $z=s,c_z=0$ in the first bracket for an individual height.
\end{proof}

For $s=1/H$ and $n\in A(z)$ we have
\begin{equation}\label{eq:fit}
  0.999D(s)\le H-w_n\le2.000001D(s).
\end{equation}
Indeed $|w_n-r_n|\le n^{-2}\le\nu D(n)$ and
$D(s)/D(n)\in[1,X^p]$. To leave a strip of width at least $0.999D(s)$ at the end of the
row, we allow for the largest possible width $H-0.999D(s)$ of each
tile. The resulting number of tiles, called the demand of the row, is
\begin{equation}\label{eq:k}
 k=\left\lfloor\frac{W-0.999D(s)}{H-0.999D(s)}\right\rfloor ,
 \qquad
 1\le\lfloor W/H\rfloor\le k\le1.00032W/H .
\end{equation}
Any $k$ distinct indices of $A(z)$ fit, leaving end width $e$ with
\begin{equation}\label{eq:end}
 0.999D(s)\le e\le H+1.001001 kD(s)
 \le H+1.002W\eps(s)\le1.18H .
\end{equation}
Indeed $k(H-0.999D(s))\le W-0.999D(s)$ and
$W<k(H-0.999D(s))+H$. Apply \eqref{eq:fit} to the sum of
the $k$ widths, then use $D(s)=H\eps(s)$.

\subsection{Rounding by Earliest Deadline}
Each index must be assigned to a group or reserved for a main row.
We label it by the group to which it belongs or by \emph{main}. For the moment we divide each index fractionally among the labels.
The tiles themselves are never cut. Let $K_z$ be the sum of the demands of all gaps
in group $z$, including those already filled. Spread this demand
evenly over the $L_z$ eligible indices. Thus each $n\in A(z)$ has
weight $a_z=K_z/L_z$ for label $z$. The weight left for the main label is
$\gamma_n=1-\sum_{z:\,n\in A(z)}a_z$.
By \eqref{eq:k}, $K_z\le1.00035z\sum W$ over its group.
For $z\ge1024m$ the factor can be replaced by $1.00003$ using
$\eps(z)<0.0000243$. Every group with $n\in A(z)$ is counted in
$F(n)$. Since $\eps(z)\ge\eps(n)$, \eqref{eq:inv} gives
\begin{equation}\label{eq:cap}
 \gamma_n\ge
 \begin{cases}
 1-1.00035\cdot0.910/0.961>0.052& n\le1035m,\\
 1-1.00003\cdot0.9835/0.9889>0.005&n>1035m .
 \end{cases}
\end{equation}
In the second range every relevant group starts beyond $1024m$.

To see how to pass from weights to whole tiles, consider a small
example. Suppose a group needs two of five eligible tiles. Its
weight is $2/5$ at each index. The first two indices supply $4/5$ of a unit. The first request
uses this weight and $1/5$ from the third index. The second uses the
remaining $1/5$ there and the weights of the last two indices. Thus the first request
can be met at position $1$, $2$ or $3$ and the second at
position $3$, $4$ or $5$, with the positions numbered within this group.
The issue is to meet all groups' requests without using a position twice.

The problem of rounding weights while controlling the error on every
prefix goes back to Tijdeman~\cite{Tij73,Tij80}. For weights that vary
with the index, see Angel, Holroyd, Martin and Propp~\cite[Theorem~2]{AHMP}.
We also need to know how far ahead the rule looks. This will let us
add new gaps without changing decisions already made.

\begin{lemma}[Scheduling]\label{lem:edf}
A deterministic schedule assigns each $n\ge m$ to one label.
Group $z$ receives exactly $K_z$ positions $\DD_z\subset A(z)$.
On every finite interval of indices, the number of occurrences of
each label differs from the sum of its weights by at most two. Decisions through index $b$ depend
only on the weights through $\lceil1.001 b\rceil$.
\end{lemma}
\begin{proof}
Give each label a separate copy of the positive half-line.
Starting at zero, lay its weights end to end in index order, using
each weight as the length of a segment. Each unit interval between consecutive
integers defines a request for one tile, which we call a job. Its release time and deadline are the first
and last indices that contribute positive length to this interval.
Each group gives a whole number of jobs, and the main label gives
infinitely many by \eqref{eq:cap}. Each job has consecutive support.

A job is available once it has been released and until it is served.
At each index serve the available job of earliest deadline, with ties
broken by a fixed order on labels and then by job number. This is the
classical earliest-deadline rule for unit jobs with release
times~\cite{Horn}. At each step the cumulative weight equals the number of indices
seen, so there is an available job. Suppose a job misses its deadline
$d'$. Let $b$ be the last index at or before $d'$ at which we served
a job of later deadline, or $m-1$ if there was none. The jobs served in $(b,d']$ and the missed job all have
deadline at most $d'$. If $b\ge m$, any one of them available at $b$
would have taken priority there. Hence all were released after $b$,
which also holds if $b=m-1$. All their weight lies in $(b,d']$. This interval
has capacity $d'-b$ and would contain $d'-b+1$ units, a contradiction.

If a label has total weight $w$ on a prefix, its first $\lfloor w\rfloor$
jobs have reached their deadlines and at most $\lceil w\rceil$ jobs
have been released. The number served lies between these two integers,
so its distance from $w$ is less than one. Subtracting the estimates
for two prefixes gives the interval bound.

Each group job released by $b$ has all its
support below $1.001b$ by Lemma~\ref{lem:common}. For a main job released by $b$, the next $201$ indices contribute
more than one unit by \eqref{eq:cap}. Hence its deadline is at most
$b+201\le1.001b$. We can therefore determine all deadlines needed
through $b$ from the stated range of weights.
\end{proof}

\section{Row Geometry and Balancing}\label{sec:geometry}
At the start of an epoch $[U,V)$ we fix the schedule for the
current record. We first fill the groups with $U\le z<V$ in increasing
order of $z$.
Each has last possible index below $1.009U$. Within the group order
its gaps by nondecreasing $H$, breaking ties by creation order.
Give the rows the increasing list of positions $\DD_z$ in successive
batches of their prescribed sizes. For any $n<n'$ in this group,
\begin{equation}\label{eq:order}
                  g_{n'}-g_n\ge r_n-r_{n'} .
\end{equation}
We then place the tiles at the remaining main positions of the epoch.
A row begun in the preceding epoch may already occupy some of its
main positions.

\subsection{Separated Bands}
To prevent many main rows from contributing to the same interval $I_x$,
we restrict their clearances to separated bands. Put
\[
 q=40,\qquad L=\lfloor0.023635\scal(U)\rfloor,\qquad
 E=\lceil0.00132\scal(U)\rceil .
\]
Intersect the epoch with an integer grid of step $L$ and call the
nonempty intersections packets. A packet $B=[b,c)$ has extension
$B^+=[b,c+E)$. Assign each packet one band
\begin{equation}\label{eq:band}
 J_j=D(U)[1+j/q,1+j/q+0.024956],\qquad 0\le j<q .
\end{equation}
Section~\ref{sec:balance} specifies the grid shift and bands. For the
first still unused main position in the epoch, use the packet of that
position and start a strip of height
\begin{equation}\label{eq:height}
 H=r_b+(1+j/q)D(U).
\end{equation}
Take a primary rectangle of short side $w>2/U$. Existence is proved
in Section~\ref{sec:finish}. For the unique $D_0=4^a m$ with
$D_0\le U<4D_0$, set
\[
 w_*=c_*\eps(4D_0),\qquad
 c_*=\begin{cases}0.000067&D_0<1024m,\\
                   0.00000646&D_0\ge1024m.\end{cases}
\]
If $w>w_*$, divide that side into $\lceil w/w_*\rceil$ equal parts,
keeping all pieces primary. Each new short side is greater than
$w_*/2>2/U$. Use one piece. The resulting short side satisfies
$2/U<w\le c_*\eps(U)$.

Cut the strip across this side, keeping the remainder primary.
Take the longest initial segment of successive unused main positions
leaving end width at least $0.999D(1/H)$. Repeat until no unused
main position remains in the epoch.

\begin{lemma}\label{lem:mainrow}
Each main row starting in $B$ uses at least one tile and only
indices in $B^+$. All its gap heights belong to $J_j$, and
$0.999D(1/H)\le e\le1.18H$.
\end{lemma}
\begin{proof}
We have $1/b<H\le1.00064/U$. The first tile fits with the reserve.
The $E$ consecutive indices beginning with this tile satisfy $n+1\le1.00801U$.
For $U<1024m$ this is below $1035m$. Write $\gamma_*=0.052$ in
this case and $0.005$ otherwise. By \eqref{eq:cap} and
Lemma~\ref{lem:edf} these indices supply at least $\gamma_* E-2$
main positions. Their total width exceeds $c_*\eps(U)$, since
\[
 \gamma_*\,0.00132-2/\scal(U)>1.00801c_* .
\]
For the late case use $1/\scal(U)\le\nu\,1024^{-d}$.
No later main position has been used, so at least one of these
tiles fails to fit. Its width is at most $1/b<H$, so the
unused width is below $H+0.999D(1/H)<1.18H$.
Finally \eqref{eq:diff} gives
$0\le r_b-r_n\le (L+E)/U^2<0.024956D(U)$.
\end{proof}

\subsection{Stability of the Schedule}
At the next epoch we recompute the schedule to include newly created
gaps. We must check that no index already used changes its label.
It suffices to show that the new gaps are too short to use any of
the indices needed to decide the current assignments.
Every end, inherited or main, is cut into two endpoint gaps of
long side $H$ and short sides
\begin{equation}\label{eq:split}
       h_1=\lambda e,\qquad h_2=(1-\lambda)e,\qquad
                        0.17\le\lambda\le0.48 .
\end{equation}
Section~\ref{sec:grid} chooses $\lambda$. The principal gaps satisfy
\begin{equation}\label{eq:generated}
 D(n)\le g_n\le2.03D(n)<1/(n+1),\qquad
 \sigma w_n g_n^{-d}\le\eps(n)^\beta<0.179 .
\end{equation}
For inherited rows use \eqref{eq:windows}, and for main rows use
\eqref{eq:band} and $n\le1.00801U$.
Since $h_i\ge0.169D(1/H)$ and $H\le1.00064/m$,
\[
 \sigma H h_i^{-d}
 \le 0.169^{-d}\del^\beta 1.00064^{\beta^2}<0.179 .
\]
This verifies the shape assumptions for all subsequent rows.

In this epoch $h_i\le0.83\cdot1.18H<0.98H$ and $g_n\le2D(U)$.
Every new inverse height is greater than $1.018\cdot1.000012U$,
so even the start of its group exceeds $1.018U$.
The new gaps therefore leave every weight through that index unchanged.
By Lemma~\ref{lem:edf}, recomputation at later epochs preserves the
schedule through $1.01U$, including all positions examined in the
present epoch. A crossing main row reaches only the next epoch.
Every index below $V$ has been used when the epoch finishes.

\subsection{Choosing the Grid and the Bands}\label{sec:balance}
Let $N_U=V-U$ and $M_U$ be the number of all main positions in
$[U,V)$, including positions already used. Write
\[
 P_U=\sum_{z:\,A(z)\cap[U,V)\ne\varnothing} a_z,\qquad
 b_B=\max_{n\in B^+}\gamma_n .
\]
The maximum $b_B$ bounds the main weight at every position a row
starting in $B$ can use. We first choose the grid to keep the sum of
these maxima small. We then distribute the packets among the bands.
One of the $L$ possible grid shifts satisfies
\begin{equation}\label{eq:shift}
 \sum_B b_B\le (M_U+2)/L+2+(1+E/L)P_U .
\end{equation}
Indeed there are at most $N_U/L+2$ packets. If a full extended
grid interval lies in $A(z)\cap[U,V)$, subtract $a_z$ from the
upper bound one for its maximum. All these subtractions are valid
simultaneously. Writing $d_z$ for the length of that intersection,
the average number of eligible grid intervals over shifts is
$(d_z-L-E+1)_+/L$. The mean sum of maxima is at most
\[
 N_U/L+2-\sum_{d_z>0}a_z(d_z-L-E)/L
 = L^{-1}\sum_{U\le n<V}\gamma_n+2+(1+E/L)P_U .
\]
Use Lemma~\ref{lem:edf}. Choose the first minimizing shift.

Arrange the $b_B$ in decreasing order, appending zeros until their
number is a multiple of
$q$. In batches of $q$ assign one packet to each band in order of
increasing current sum, with fixed tie orders. The range of the sums
stays at most one, since the differences between any two old sums
and between their two increments have opposite signs or one is zero.
If $B_U$ is the largest sum and $Q_U$ the largest number of actual
packets in a band, then
\begin{equation}\label{eq:loads}
 B_U\le1+q^{-1}\sum_B b_B,\qquad Q_U\le1+(N_U/L+2)/q .
\end{equation}

\section{Counting the Principal Gaps}\label{sec:count}
Fix a test interval $I_x$. In an inherited row the order of the tiles
controls the number of gaps with heights in $I_x$. In a main row the
same control holds within a packet. To combine these bounds, we
assign each contribution to positions in a single schedule. An index used in a main row cannot also be assigned to a group.
Consequently we will take the maximum of the two leading coefficients
when we sum over indices. Adding them would exceed the available
capacity.
\begin{lemma}\label{lem:principal}
After any finite number of rows constructed by the rules above,
$\fp(x)=0$ for $x\le Y/2$. For $x>Y/2$,
\begin{equation}\label{eq:principal}
 \frac{\fp(x)}{\eps(x)}\le0.8842-0.82(Y/x-1)_+ .
\end{equation}
\end{lemma}
\begin{proof}
All such heights are at most $2D(m)$, and $\inf I_x>1/x$.
For the remaining case set
\begin{align*}
 S&=(\sigma x)^{1/p}=m(x/Y)^{1/p}>0.6m,\qquad v=Y/x,\\
 A&=0.99888,\qquad B_*=1.673,\quad Z=1.6586,\qquad a=\max(A,m/S).
\end{align*}
The relation $D(S)=1/x$ explains the role of $S$. We are looking
for gaps of height close to $1/x$, and a tile near index $S$ leaves
a gap of just this order. More precisely, if a tile contributes, then
$1<xg_n\le X$.
In an inherited row $D(n)\le g_n\le2D(n)$, hence
$S/X^{1/p}\le n\le2^{1/p}S$. Its group satisfies
$aS\le z\le2^{1/p}S$ by Lemma~\ref{lem:common}. For main rows
the corresponding bound is $S/X^{1/p}\le U\le 2^{1/p}S$
with $U\ge m$.

We use two ranges of $S$. The following constants apply to all
contributing groups and epochs in their respective ranges.
\begin{center}
\begin{tabular}{c|cccc}
 & $k_0$ & $h_0$ & $c_{\min}$ & leading charge $C_1$\\ \hline
 $S\le600m$ & $1$ & $0.001896$ & $0.038$ & $1.0832$\\
 $S>600m$ & $588$ & $0.000865$ & $0.011$ & $1.079$
\end{tabular}
\end{center}
In fact $z,U\ge k_0m$, so that $1/(z\eps(z)^{1+p})\le h_0$
and likewise for $U$. In the first range $z\le600\cdot2^{1/p}m<1024m$,
which gives the larger lower bound $c_z\ge c_{\min}$.

\paragraph{Inherited rows.}
By \eqref{eq:order} and \eqref{eq:diff}, the extreme contributing
indices in group $z$ differ by at most $1.00065^2 z^2D(x)+1$.
Their inclusive interval contains at most
$a_z(1.00065^2 z^2 D(x)+2)+2$ group positions.
Since $x=1/D(S)$, we have
$z^2D(x)=(z/S)^{p^2}z\eps(z)^{1+p}\ge A^{p^2}/h_0$.
Using $w_n\le 1/z$ and $L_z\ge0.961 z\eps(z)$, the total width
from this group is at most
\begin{equation}\label{eq:inh}
 1.046 D(x)\sum_{n\in\DD_z}\frac1{\eps(n)}+\frac2z ,
 \qquad
 \frac{1.00065^2+2h_0/A^{p^2}}{0.961}<1.046 .
\end{equation}
This estimate uses all of $\DD_z$ and hence also applies when only
part of the group has been filled.

\paragraph{Main rows.}
For a contributing epoch, $U/x\le 2\eps(U)$, so
\[
 D(x)/D(U)\le(2\del)^p<0.000044 .
\]
By \eqref{eq:band} only one band can meet $I_x$. Within one
packet all row heights agree. The same distance estimate, using
$n+1\le1.00801U$ on its extension, bounds the count by
$K b_B U^2 D(x)+2b_B+2$, with $K=1.0161$.
The total count in the epoch is at most
$K U^2 D(x) B_U+4Q_U$. Since $K U^2D(x)\ge1/h_0$,
\eqref{eq:shift}--\eqref{eq:loads} and $E/L<0.056$ bound the width by
\begin{equation}\label{eq:maincount}
 K U D(x)\left(\frac{M_U+4h_0 N_U}{40L}
 +\frac{1.056}{40}P_U+
 1+\frac{2/L+2}{40}+4h_0(1+2/40)\right).
\end{equation}
Count each row at the packet of its start, including a crossing row.

\paragraph{Charging the two types together.}
Consider the schedule fixed at the beginning of the current epoch.
By the stability proved in Section~\ref{sec:geometry}, the assignments
and weights used in the preceding estimates agree with those of this
schedule, including the positions examined across epoch boundaries.
Each position belongs to exactly one label. Each charged position lies
in $[aS,B_*S]$. For a group in $P_U$ we have
$U/1.00065\le z<V$ and $\DD_z\subset[z,1.00065V]$.
The bounds follow from $1/(1.00065 X^{1/p})>A$ and
$1.00065\cdot1.008\cdot2^{1/p}<B_*$.

We assign the width in each bound to the indices that occur in it.
For comparison with \eqref{eq:inh}, one unit at index $n$ will mean
a width of $D(x)/\eps(n)$. In
\eqref{eq:maincount}, $L\ge0.023634\,\scal(U)$, so the $M_U$
term costs at most $1.0749$ units per main index. The $N_U$ term
adds at most $4h_0\cdot1.0749$ per index of the epoch.
Charge each first occurrence of a group in $P_U$ to its positions.
Since $U\le1.00065 z$, the cost is at most
\[
 \frac{K\cdot1.056\cdot1.00065}{40\cdot0.961}<0.028
\]
per group position. At a repeat, $A(z)$ contains the first index
of the later epoch by consecutiveness. Thus the weights of repeats
sum to at most one per epoch. Their cost and the constant terms in
\eqref{eq:maincount} together are at most $1.102 U D(x)$ per epoch,
using $2/L\le2\nu/0.023634$.

A main position is charged at most $1.0749$ units before the common
error term. A group position can receive both the $1.046$ units in
\eqref{eq:inh} and the $0.028$ units just estimated. Since no position
is of both types, the total leading charge at a position is at most
$\max(1.0749,1.046+0.028)+4h_0\cdot1.0749\le C_1$.
Dividing by $\eps(x)$, the resulting contribution is at most
\begin{align}
 \frac{C_1}{x}\sum_{aS\le n\le B_*S}\frac1{\eps(n)}
 &\le\frac{C_1}{p}\left((B_*+1/S)^p-a^p\right)\notag\\
 &\le C_1\left(0.7486-\frac{(v-1)_+}{p}\right).
 \label{eq:lead}
\end{align}
We integrated the increasing function $1/\eps(u)$ over
$[aS,B_*S+1]$ and used
$S^p=\sigma x$ and $a^p\ge A^p+(v-1)_+$.

\paragraph{The two remaining errors.}
The epochs in the count lie in $[aS,B_*S]$, with lengths at least
$0.007999 U$. Their normalized error is bounded by
\begin{equation}\label{eq:epoch-error}
 \frac{1.102}{0.007999}(B_*-a)\eps(S).
\end{equation}
For $v\le1$, this is at most $0.0294$ in the first range of $S$
and $0.0028$ in the second, using $S\ge k_0m$.
For $v\ge1$ only the first range occurs, and the expression becomes
$1.102\del(B_*v^{\beta/p}-v)/0.007999$. Its derivative on $[1,2]$
is below $-0.018$.

For every unshortened contributing group with interval $\mathcal S_z$,
\[
  \frac2z\le\frac{2.001}{c_{\min}}\int_{\mathcal S_z}
                          \frac{du}{u\scal(u)} .
\]
Indeed $|\mathcal S_z|\ge(c_{\min}-\nu)\scal(z)$ and its upper endpoint
is at most $1.000012z\le ZS$. There are fewer than $90$ shortened
groups, since their epochs are disjoint in $[0.990S,B_*S]$
and each has length at least $0.007999\cdot0.990S$.
After normalization these shortened groups contribute at most
$181/(S\eps(x))<0.00015$, since
$S\eps(x)=m\del^p(S/m)^{1-p\beta}$.

Integrating on $[aS,ZS]$, the other group errors are at most
\begin{equation}\label{eq:group-error}
 \frac{2.001}{d c_{\min}}\frac{a^{-d}-Z^{-d}}{S\eps(S)^{1+p}}
 \le \frac{2.001 h_0}{d c_{\min}}(a^{-d}-Z^{-d})
                         \max(1,v)^{\rho/p}.
\end{equation}
For $v\le1$ this is below $0.0436$ in the first range and $0.0686$
in the second. For $v\ge1$ the variable factor on the right is
$v^{-\beta}-Z^{-d}v^{\rho/p}$. The negative of the derivative of
the entire right side is bounded below on $[1,2]$ by
\[
 \frac{2.001\cdot0.001896}{0.038d}
 \left(\beta 2^{-p}+ Z^{-d}\frac{\rho}{p}2^{\rho/p-1}\right)>0.024 .
\]
Adding \eqref{eq:lead}--\eqref{eq:group-error} gives constant terms
at most
\begin{align*}
 1.0832\cdot0.7486+0.0294+0.0436+0.00015&<0.8842,\\
 1.079\cdot0.7486+0.0028+0.0686+0.00015&<0.8842 .
\end{align*}
The saving for $v\ge1$ has coefficient
$1.0832/p+0.018+0.024>0.82$. This proves \eqref{eq:principal}.
\end{proof}

\section{A Bound for the Row Ends}\label{sec:endpoints}
An endpoint gap may itself generate two further endpoint gaps.
We organize the rows created after the first stage into a forest,
making each row that fills an endpoint gap a child of the row that
created it. Roots are main
rows and rows filling first-stage or principal gaps. Each split
contributes two recorded endpoints even if neither has been filled.
As a first step we bound the total height of the roots above each
scale. We then estimate how much one root and all its descendants
can contribute at that scale.

\subsection{Root Heights above a Given Scale}
For $b\ge1$ put
\begin{align*}
 u_b&=\min\{1,\max\{1/350,1.002(2\del b)^{1/t}\}\},\\
 v_b&=\max\{1,(2.03\del b)^{1/p}\},\\
 \T(b)&=0.002624+
 1.503\left(\frac{0.5}{M}+\del\frac{350^{t-1}-u_b^{1-t}}{t-1}\right)
 +2.03\left(\frac{\del}{M}+\del\frac{1-v_b^{-\beta}}{\beta}\right).
\end{align*}
The function $\T$ is positive and nondecreasing. It bounds the total
height of the roots that can contribute at scale $1/(bm)$.

\begin{lemma}\label{lem:roots}
The current primary semiperimeter and the heights of all main
rows already cut sum to at most $0.002624$. The sum of the heights
of all roots of height at least $1/(bm)$ is at most $\T(b)$.
\end{lemma}
\begin{proof}
Dividing a primary body of area $A$ increases its semiperimeter by
at most $A/w_*$. Within a block $D_0\le U<4D_0$ no descendant
primary body of a subdivided piece can require further subdivision,
because its short side cannot increase. The divided regions in a
block are disjoint, and all indices below $D_0$ have already been
used when its first epoch begins. By \eqref{eq:tail} their area is
at most $C/D_0$. Thus the cost of all subdivisions is at most
\begin{equation}\label{eq:subdivision}
 \frac{C4^\beta\nu}{1-4^{-d}}
 \left(\frac1{0.000067}+
 \left(\frac1{0.00000646}-\frac1{0.000067}\right)1024^{-d}\right)
 <0.00145 .
\end{equation}
Here $1024=4^5$. Each main cut decreases the primary semiperimeter
by its height. Apply Lemma~\ref{lem:available}.

For a first-stage gap of height at least $1/(bm)$, the packet start
$i$ satisfies $2f(i)\ge1/(bm)$. Its tile index is below $1.002i$
and hence at most $mu_b$. Bound the sum over these gaps by all gap
heights through $\lfloor mu_b\rfloor$. Lemma~\ref{lem:packet}
and the integral of $f$ give the second term in $\T(b)$.
A principal gap of that height has index at most $mv_b$ by
\eqref{eq:generated}. Summing $2.03D(n)$ and bounding by the first
term plus the integral gives the last term.
\end{proof}

\subsection{A Finite Recurrence}
Each endpoint gap has long side equal to the height $H$ of the
row that created it. To sum these widths, record the pair $(y,H)$
for each endpoint gap, where $y$ is its short side. In the notation
of measures, $\mu$ puts mass $H$ at $y$. Thus $\int f(y)\,d\mu(y)$
is simply the sum of $Hf(y)$ over the recorded pairs, counting
repetitions. Put
\[
 A=[0.1699,0.4801]\cup[0.5199,0.8301].
\]
The set $A$ consists of slightly enlarged ranges for the two
fractions in \eqref{eq:split}. When we split an end of width $e_*$,
only earlier heights $y$ with $y/e_*\in A$ can interfere with our
choice. The next lemma bounds their contribution even if we restrict
attention to a subset of the root trees.
\begin{lemma}[Finite Recurrence]\label{lem:local}
Let $T$ be the sum of the heights of the roots in the selected forest.
For every $e_*>0$, using only its endpoints,
\begin{equation}\label{eq:local}
       \int_{y/e_*\in A} (y/e_*)\,d\mu(y)\le 2.73 T.
\end{equation}
\end{lemma}

The key geometric restriction is that a child with height $h$
in a gap of width $H$ fits at least $\lfloor H/h\rfloor$ tiles.
Its own end width is thus at most $H-0.999 h\lfloor H/h\rfloor$.
This bound limits the total height of the next generation even
when the child is nearly as tall as its parent.

\begin{proof}
Fix $e_*$. In a subtree with top row of height $H$, divide the
contribution to \eqref{eq:local} by $H$. Set $u=H/e_*$. If the top
row does not split an end, the contribution is zero. Otherwise the
two endpoint heights are $aH$ and $bH$, where
\[
 a+b\le1.18,\qquad 0.17\le a/(a+b)\le0.48,\qquad
 0<a,b\le0.98 .
\]
For one endpoint with ratio $a$, its contribution including its
subtree, after normalization, is
\begin{equation}\label{eq:recursive}
   au\one_{A}(au)+a\,V_{\mathrm{child}},
\end{equation}
where $\one_A(au)$ equals one if $au\in A$ and zero otherwise.
The first term counts the endpoint itself. In the second term,
$V_{\mathrm{child}}$ is the contribution from the rows below this
endpoint divided by the child height $aH$. We take it to be zero if
there is no child. The factor $a$ converts this quantity back to
units of the parent height $H$. If the child splits an end,
the child has sum of ratios at most
\begin{equation}\label{eq:childcap}
 \min\{1.18,\ 1/a-0.999\lfloor1/a\rfloor\}.
\end{equation}
This uses \eqref{eq:k}, \eqref{eq:fit} and $1-2.000001\del>0.999$.

\paragraph{States.}
The ratio $u$ may take any positive value. To obtain a finite table,
we group the ratios $u$ into intervals and round the upper bound
on $a+b$ upwards. Each entry must bound every row in its two ranges,
regardless of the number of generations below it.
Set $Q=400$, $P=10^8$. Values in the table are integers in units
$1/P$. For the height coordinate use integer boundaries $d_0=P/10$,
$d_{j+1}=\lceil101d_j/100\rceil$ up to and including the first
$d_{J-1}\ge200P$, and put $d_J=+\infty$, $d_{-1}=0$.
Use state $j$ for $d_{j-1}<Pu\le d_j$. The second coordinate
$k\in\{0,\ldots,472\}$ gives a bound $k/Q$ on the sum of ratios
if the row splits. Let $D_{j,k}$ be the integer upper bound we
construct. The entries with $j=0$ vanish. Indeed $u\le0.1$, and every
descendant has an even smaller ratio, below the lower endpoint
of $A$.

\paragraph{One branch.}
For $1\le i\le392$ representing $(i-1)/Q<a\le i/Q$, put
\[
 K_i=\min\left(472,
 \left\lceil Q\left(\frac Q{i-1}-0.999\left\lfloor\frac Qi\right\rfloor
 \right)\right\rceil\right),\qquad K_1=472,
\]
where the displayed formula with $i-1$ in the denominator is used
only for $i>1$. It bounds the child state by \eqref{eq:childcap}.
Enclose $Pau$ by the interval
\[
 L=\lfloor(i-1)d_{j-1}/Q\rfloor,\qquad
 R=\lceil i d_j/Q\rceil,
\]
with $R=+\infty$ for $j=J$. Write $\iota(s)$ for the least
nonnegative index $h$ with $s\le d_h$.
Let $s_{ji}$ be the maximum element of $[L,R]\cap PA$, or zero
if the intersection is empty.

An integer upper bound for \eqref{eq:recursive} in units $1/P$ is
\begin{equation}\label{eq:branch}
 Z_{ji}=s_{ji}+\left\lceil\frac iQ
      \max_{\iota(L)\le h\le\iota(R)}D_{h,K_i}\right\rceil .
\end{equation}
The maximum includes both boundary states, whether or not the
child height can attain them. A maximum over the entire range is needed
because the table need not be monotone in height.

\paragraph{Combining the branches.}
Use the maximum of zero and $Z_{ji}+Z_{ji'}$ over pairs
$1\le i,i'\le392$ satisfying
\begin{equation}\label{eq:pairs}
 i+i'\le k+1,\qquad
 520(i-1)\le480 i',\qquad 170(i'-1)\le830 i.
\end{equation}
Indeed $i-1<Qa$, $i'-1<Qb$ and $Q(a+b)\le k$ give the first
condition. The other two follow from the bounds on $a/(a+b)$.
Thus every actual split gives a pair admitted to the maximum.
The computed row is nondecreasing in $k$ because the pair sets are nested.

\paragraph{Finite computation.}
For $0<j<J$ the right side of \eqref{eq:branch} uses only earlier
rows, as $\lceil392 d_j/Q\rceil\le d_{j-1}$. For $j=J$ initialize
the last row to zero and apply the same update simultaneously to
all its entries until a fixed row is reached. For the proof it suffices to verify that the last row dominates
its own update. For this final
row the program uses $2d_{J-1}$ in place of $+\infty$ for $R$.
This has the same upper state $J$ and exceeds $\max(PA)$, the
only two uses of this endpoint.

The accompanying \texttt{check\_endpoint\_tree.py} implements the
integer formulas. With the constants above its results are
\[
 \begin{array}{ll}
 J & 765\\
 D_{J,472} & 205843279\\
 \max_{0\le j\le J}D_{j,472} &272293196 .
 \end{array}
\]
The program checks the fixed point by applying the update once more
and comparing every entry. It also checks the global bound. Induction
on the number of rows in a finite subtree now shows that its normalized
contribution is at most $D_{j,k}/P$ for every applicable state.
In particular this induction covers arbitrarily many consecutive
visits to the last height state. Each root therefore contributes
at most $2.73$ times its height. Summing over roots proves the lemma.
\end{proof}

\subsection{Choosing the Splits}\label{sec:grid}
We choose the split of each row end after its width is known.
We use the recurrence to bound the total length of the intervals of
split parameters that would put either child in a cell already near
capacity.
Define the endpoint allowance for a normalized test index $b$ by
\begin{equation}\label{eq:E}
 \E(b)=8.92\,\T(5b)+0.00035<0.097 .
\end{equation}
Replacing $u_b$ by $1$ and $v_b^{-\beta}$ by $0$ in $\T(b)$ gives
the uniform bound. We retain the dependence on $b$ because the first
few intervals in Section~\ref{sec:finish} require a sharper estimate.

\begin{lemma}\label{lem:endpoints}
The splits in \eqref{eq:split} can be chosen one by one to ensure
$\fe(x)/\eps(x)\le\E(x/m)$ simultaneously for all $x\ge m$.
\end{lemma}
\begin{proof}
The lengths of the windows $I_x$ vary with $x$. To control all
of them with a single grid, we change coordinates so that their
images have uniformly bounded length. Put
$V(h)=1/\eps(1/h)=h^{-\beta}/\sigma$.
Partition the positive axis in this coordinate into half-open cells
of length $\beta/100$. A gap of width $W$ and height $y$ contributes
$WV(y)$ to its cell. The image of $I_x$ has length at most $\beta$
since $h>1/x$ there and $|V'(h)|=\beta h^{-p}/\sigma$.
Thus it meets at most $101$ cells.

For a cell $J$ put
$R_J=\max(1,\sup\{1/(mh): V(h)\in J\})$.
We maintain cell mass at most
\[
       \big(8.91\T(5R_J/1.0001)+0.00030\big)/101 .
\]
When splitting an end of width $e$, forbid cells of mass greater
than $8.91\T(5R_J/1.0001)/101$. Seek
$\lambda\in[0.17,0.48]$ such that $V(\lambda e)$ and
$V((1-\lambda)e)$ are both allowed.

For either candidate height $h$ we have $V(h)>3100$.
Any height $y$ in the same cell satisfies
$0.9999<h/y<1.0001$ by the cell length. A cell meets at most one
of the two candidate ranges. If it contains an old atom then
$y/e\in A$. Each such atom comes from a tree with root height
at least $0.1699e$, since heights decrease along paths.
Put $b_*=\max(1,1/(0.1699em))$. For every cell in question,
\[
 5R_J/1.0001\ge b_* ,
\]
because $h\le0.83e$ and $0.83\cdot1.0001<5\cdot0.1699$.
Thus all relevant atoms come from trees with total root height
at most $\T(b_*)$, and each forbidden cell has mass greater than
$8.91\T(b_*)/101$.

For each old atom at $y$ in a forbidden cell, the length of the
cell's preimage in $\lambda$ is at most
$\sigma(1.0001y)^p/(100e)$ by differentiation. Multiply the
excluded length of each such cell by its mass divided by
$8.91\T(b_*)/101$, a factor greater than one. Using the preimage
bound separately for each summand of the mass gives total excluded
length at most
\[
 \frac{1.011}{8.91\T(b_*)}
 \int_{y/e\in A}(y/e)\,d\mu(y)
 \le \frac{1.011\cdot2.73}{8.91}<0.31 .
\]
Here \eqref{eq:local} is applied to the selected root trees.
There are only finitely many occupied cells at this step.
The remaining set contains an interval of positive length.
Choose the first eligible rational in a fixed enumeration.

Both new atoms together add mass at most
\[
 \frac{2\cdot0.169^{-\beta}1.00064^{1-p\beta}}{M\del^p}
 <\frac{0.00030}{101},
\]
by $h_i\ge0.169D(1/H)$ and $H\le1.00064/m$.
Finally if a cell meets the image of $I_x$, then
$R_J\le1.0001x/m$ by the same cell ratio bound. Indeed the
coordinate on this test interval is at least
$1/(X^\beta\del)>3100$. For $y\in I_x$ one has
$1/\eps(x)\le X^\beta V(y)$. Summing the mass bounds over the
at most $101$ cells proves the claim by
$X^\beta\cdot8.91<8.92$ and $X^\beta\cdot0.00030<0.00035$.
\end{proof}

\section{Closing the Induction}\label{sec:finish}
Two assertions remain. After each row the recorded widths must still
satisfy \eqref{eq:inv}. Before each main row there must also be a
primary rectangle wide enough to supply the strip. The second assertion
will follow from the first by summing over the eligible indices of
each waiting gap.
\begin{lemma}\label{lem:restore}
At any finite stopping point after completed rows, the estimates
above imply \eqref{eq:inv}. They use only the schedule available at
the start of the current epoch and the earlier choices.
\end{lemma}
\begin{proof}
If $x\le Y/2$, no principal gap made after the first stage contributes.
Write $b=x/m\le1/(2\del)<2048$. For $2^i\le b\le2^{i+1}$,
Lemmas~\ref{lem:G} and \ref{lem:endpoints} imply
\begin{equation}\label{eq:budget}
 \frac{G(x)+\fe(x)}{\eps(x)}
 \le \B(2^i)(2J_*-1/X)+\E(2^{i+1}).
\end{equation}
We use the left endpoint for $\B$ because it is nonincreasing
and the right endpoint for $\E$ because it is nondecreasing.
To reproduce the table, use $h_*=1/(M\del^{1+p})$ from
\eqref{eq:small} in \eqref{eq:B} and round the final bounds upwards
to five decimal places. Using the coarser bound $0.001896$ from
Section~\ref{sec:count} at the outset would raise the last digit
in the columns $i=2$ and $i=9$.
\begin{center}
\begin{tabular}{c|cccccc}
 $i$ & 0 & 1 & 2 & 3 & 4 & 5\\ \hline
 bound & .90294 & .90906 & .90763 & .90639 & .90534 & .90446\\[4pt]
 $i$ & 6 & 7 & 8 & 9 & 10 & \\ \hline
 bound & .90372 & .90309 & .90293 & .90280 & .90261 &
\end{tabular}
\end{center}
Each bound is below $0.910$. Replacing $\E(2^{i+1})$ throughout by
$0.097$ would give an insufficient estimate on the first few intervals.

For $x>Y/2$ the two kinds of principal gaps can both contribute.
As $x$ increases from $Y/2$ to $Y$, the bound for the first-stage
gaps decreases while that for the later gaps increases. We combine
them before taking a maximum. Since $x>1035m$, the required bound is
$0.9835$. Put $u=(Y/x-1)_+$.
By Lemmas~\ref{lem:G}, \ref{lem:principal} and \ref{lem:endpoints},
\[
 \frac{F(x)}{\eps(x)}
 \le (0.002+0.812u)+(0.8842-0.82u)+0.097
 \le0.9832<0.9835 .
\]
The same bounds hold at the beginning with empty records for
principal and endpoint gaps. The counting argument in
Section~\ref{sec:count} uses the positions of groups already scheduled,
and the endpoint argument uses the forest already present when each
split was chosen. This proves the assertion about dependencies.
\end{proof}

\begin{lemma}\label{lem:room}
Immediately before a main cut in $[U,V)$ a primary rectangle with
short side greater than $2/U$ exists.
\end{lemma}
\begin{proof}
All inherited rows of the epoch have been placed. Every waiting
gap now has $s=1/H\ge V$, including those made by any main rows
already cut in this epoch. Use the individual-height estimate in
Lemma~\ref{lem:common}. Its indices all exceed $s$, and
\[
 \sum_{\substack{i\ge V\\ H\in I_i}}\frac1{i^2\eps(i)}
 \ge 0.9993\,\scal(s)\frac{1.00065^{-1-d}}{s^2\eps(s)}
 >0.998H .
\]
Multiplying by $W$ and summing, the waiting area is at most
\[
 \frac1{0.998}\sum_{i\ge V}\frac{F(i)}{i^2\eps(i)}
 \le\frac{0.9835}{0.998}(V^{-1}+V^{-2}).
\]
All positions at least $\lceil1.009U\rceil$ are untouched by
Section~\ref{sec:geometry}, so the unplaced area is at least
$1/(1.009U+2)$ by \eqref{eq:tail}. Since $V\ge1.007999U$,
the primary area exceeds $0.012/U$.
If all primary short sides were at most $2/U$, their total area
would be at most $2\cdot0.002624/U$ by Lemma~\ref{lem:roots}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:packet} and \ref{lem:available} give the first stage,
with the initial width estimate of Lemma~\ref{lem:G}.
Lemma~\ref{lem:restore} gives \eqref{eq:inv} at the transition.
Assume it holds at the start of an epoch and fix the schedule of
Lemma~\ref{lem:edf}. The assigned inherited rows fit by
\eqref{eq:fit}--\eqref{eq:end}. The packet shift and bands can be
fixed before any main cuts, using only this schedule and its weights.
Each main cut is possible by Lemma~\ref{lem:room}, followed by
Lemma~\ref{lem:mainrow}. Select the first suitable body in a fixed
enumeration, extending the order to new rectangles by a fixed rule.
For either type of row, choose the split by Lemma~\ref{lem:endpoints}.
Lemma~\ref{lem:restore} then gives \eqref{eq:inv} for the enlarged
record. The schedule remains fixed until the end of the epoch.

Each epoch starts with finitely many recorded gaps. Every gap created during the epoch belongs to a later group. Each new main row
uses at least one unused index of this epoch. Hence the epoch
finishes after finitely many rows and every index below its end
has been used exactly once. Stability guarantees that positions used
ahead of the epoch boundary retain their labels. Every operation
partitions a free rectangle. All placements are permanent and any
two tiles have disjoint interiors by the end of a finite epoch.
Area equality gives coverage up to a null set.
\end{proof}

\section{Continuation from Prescribed Gaps}\label{sec:prescribed}
A thin rectangle can have very small area but a large semiperimeter.
Consequently, charging the full semiperimeter of every component of
the free region may rule out an application of Theorem~\ref{thm:main}.
We give a second criterion that takes account of the distribution of
the short sides. A prescribed gap contributes its short side to the
semiperimeter estimate, together with an allowance for a possible
unused row end. Its long side enters a separate bound on demand.
We retain the independent choices $1/(n+1)\le w_n,r_n\le1/n$ and the
area sum $A_m$ from Theorem~\ref{thm:main}. Here $m$ denotes the first index to be packed and is no longer tied to $N$.
We change the parameters to
\begin{align*}
 p&=1.318,\qquad \beta=p-1=0.318,\quad d=2-p=0.682,\quad \rho=2-p^2=0.262876,\\
 \sigma&=1,\qquad D(x)=x^{-p},\quad\eps(x)=x^{-\beta},\quad
 \scal(x)=x^d,\quad Y=m^p.
\end{align*}
In particular $I_x=[r_x+x^{-p},r_x+2x^{-p}]$ for integers $x\ge m$.

There are two kinds of starting regions. The finite or countable family of \emph{primary rectangles}
has total semiperimeter $S_0$, where a rectangle with sides $w,l$
contributes $w+l$. Each of the finitely many \emph{initial gaps} has
long side $W$ and short side $H$. Put
\[
 F_0(x)=\sum_{H\in I_x}W,\qquad
 C_0=S_0+\sum H+
 \sum_{W>0.1995H^{d}}(2H+1.002WH^{\beta}).
\]
The sums run over the initial gaps, with multiplicity. The quantity
$F_0(x)$ measures competition for tile $x$. The last sum in $C_0$
pays for row ends that may have to be returned to the primary
rectangles when an initial gap is filled.

\begin{theorem}[Continuation]\label{thm:cont}
Let $m\ge5\cdot10^{11}$ be an integer. Suppose the primary rectangles and
initial gaps have disjoint interiors and total area $A_m$. Assume
$H\le1/m$ for all initial gaps, $C_0\le0.00442$, and
\begin{equation}\label{eq:init}
 F_0(x)\le x^{-\beta}
 \begin{cases}
 0.887 & m\le x\le m^p/2,\\
 0.005+0.845(m^p/x-1)_+ & x>m^p/2 .
 \end{cases}
\end{equation}
Here $t_+=\max(t,0)$. Then the regions admit a packing of all $R_n$, $n\ge m$.
\end{theorem}

\begin{corollary}\label{cor:plain}
For every integer $m\ge5\cdot10^{11}$, any finite or countable
family of rectangles of area sum $A_m$ and total semiperimeter at
most $0.00442$ admits the tail from $m$. In particular,
one rectangle of area $A_m$ and aspect ratio at most
$1.95\cdot10^{-5}m$ suffices.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:cont} with no initial gaps. For aspect ratio
$a\ge1$ in the stated range the squared semiperimeter is
$A_m(a+2+1/a)\le C(1.95\cdot10^{-5}+3/m)<(0.00442)^2$ by \eqref{eq:tail}.
\end{proof}

\subsection{Scheduling and Row Geometry}\label{sec:classicschedule}
The proof follows Sections~\ref{sec:schedule}--\ref{sec:finish}
with two changes. Adjacent bands may now meet, and a wide initial
gap may leave an end that we return to the primary rectangles.
Starting with the prescribed record $F_0$, we maintain
\begin{equation}\label{eq:classicinv}
 x^\beta F(x)=x^\beta(F_0(x)+\fp(x)+\fe(x))\le0.961 .
\end{equation}
Use $V=U+\lfloor0.007U\rfloor$ and
$\mathcal S_z=[z,\min\{V,z+\lfloor0.022z^d\rfloor\})$.
As in Lemma~\ref{lem:common},
\begin{equation}\label{eq:common}
 n\in A(z)\ \Longrightarrow\ z\le s<n\le1.00041z,\qquad
 L_z\ge0.977z^d .
\end{equation}
Indeed $s\le1.000005z$ and $1<nH\le1.0004$ for $H\in I_n$.
Put $\tau=z^{-\beta}\le0.000191$. For any integer between
$z+1.0221z^d$ and $z+1.9997z^d$ we have
\[
 \frac{1+1.0221\tau}{1+0.022\tau}\ge1+\tau\ge nr_n+n^{-\beta},
 \qquad
 nr_n+2n^{-\beta}\ge1-\tau^3+2\tau(1-2\beta\tau)
 \ge1+1.9997\tau .
\]
This gives a common interval of at least $0.9776z^d-1$ integers.
Since $|w_n-r_n|\le n^{-2}$ and $n^{-d}<10^{-6}$,
\[
 0.999H^p\le n^{-p}-n^{-2}\le H-w_n\le2n^{-p}+n^{-2}
 \le2.000001H^p.
\]
With the demand
\eqref{eq:k} we obtain
\begin{equation}\label{eq:classicend}
 k\le1.0002W/H,\qquad 0.999H^p\le e\le H+1.002WH^\beta .
\end{equation}
Thus $K_z\le1.0003z\sum W$ and
$\gamma_n\ge1-1.0003\cdot0.961/0.977>0.016$.
The proof of Lemma~\ref{lem:edf} applies, with $64$ further indices
sufficient to complete a released main job.

Keep the order of inherited rows, the shift rule \eqref{eq:shift}
and the balancing rule \eqref{eq:loads}. Use adjacent bands with
\[
 q=33,\quad L=\lfloor0.02903U^d\rfloor,\quad
 E=\lceil0.00127U^d\rceil,\quad
 J_j=U^{-p}[1+j/q,1+(j+1)/q].
\]
For $D_0=2^a m\le U<2D_0$ take $w_*=0.00002(2D_0)^{-\beta}$.
After subdivision $2/U<w\le0.00002U^{-\beta}$, since $w_*/2>2/U$.
Use height \eqref{eq:height} and reserve $0.999H^p$.
We have $1/b<H\le1.0004/U$, so the first tile fits. The next
$E$ positions starting with it have $n+1\le1.00701U$ and
supply at least $0.016E-2>0.0000202U^d$ main labels. Their total
width exceeds $w$. Thus the argument of Lemma~\ref{lem:mainrow}
gives $e\le1.2H$ and $g_n\in J_j$, since \eqref{eq:diff} gives $r_b-r_n\le(L+E)/U^2<U^{-p}/33$.

Split ends with $e\le1.2H$ using $\lambda\in[0.20,0.46]$.
If $e>1.2H$, return the whole end to the primary family. By
\eqref{eq:classicend} this requires $W>0.1995H^d$.
Only an initial gap can have this property. Indeed the principal
gaps and the two types of endpoint gaps satisfy
\begin{align*}
 n^{-p}\le g_n&\le2.020n^{-p}<1/(n+1),&
 w_n g_n^{-d}&\le n^{-\beta^2}<0.1995,\\
 0.1998H^p\le h_i&\le0.96H,&
 Hh_i^{-d}&\le0.1998^{-d}(1.0004/m)^{\beta^2}<0.1995 .
\end{align*}
The semiperimeter $H+e$ of every returned end is covered by the
surcharge in $C_0$. As $g_n\le2U^{-p}$, all new inverse heights
exceed $1.04U$ and all new groups start beyond $1.039U$.
Every position used in this epoch is below $1.008U$.
Since $1.001\cdot1.01<1.039$, the new groups cannot affect the
schedule through $1.01U$ by Lemma~\ref{lem:edf}.

\subsection{Principal Gaps with Adjacent Bands}
An interval $I_x$ can now meet two bands. The lengths of its two intersections add up to at most the length
of $I_x$. Thus the main term in the count uses this length only
once, although we must allow for two rounding errors.
We prove the following counterpart of Lemma~\ref{lem:principal}.
\begin{equation}\label{eq:fP}
 \fp(x)=0\quad(x\le Y/2),\qquad
 x^\beta\fp(x)\le0.882-0.845(Y/x-1)_+\quad(x>Y/2).
\end{equation}
Vanishing follows from $g_n\le2m^{-p}$. Otherwise put
$S=x^{1/p}>0.59m$, $v=Y/x$ and $a=\max(0.9992,m/S)$.
For a contribution $1<xg_n\le1.0004$. Thus
$S/1.0004^{1/p}\le n\le2^{1/p}S$ in an inherited row, with
the same bounds on $U$ for a main row. In particular contributing
$z,U$ lie in $[aS,1.692S]$ by \eqref{eq:common}.

By \eqref{eq:diff} and \eqref{eq:order} the extreme contributing
indices in the group differ by at most $1.0009z^2x^{-p}+1$.
The inherited count is at most $a_z(1.0009z^2x^{-p}+2)+2$. Since
$z^2x^{-p}\ge0.9992^{p^2}z^\rho>1180$, the width is bounded by
\[
             1.0263x^{-p}\sum_{n\in\DD_z}n^\beta+2/z
\]
as in \eqref{eq:inh}, using $(1.0009+2/1180)/0.977<1.0263$.

Within a main packet $n+1\le1.00702U$. The count is at most
$1.0142b_BU^2|I_x\cap J_j|+2b_B+2$ by the same difference formula.
At most two bands meet $I_x$ since $U^px^{-p}\le2.001x^{-\beta}<1/33$.
Their intersection lengths with $I_x$ sum to at most $x^{-p}$.
The count per epoch is thus at most $1.0142 U^2x^{-p}B_U+8Q_U$.
As $1.0142 U^2x^{-p}\ge U^\rho$ and $8m^{-\rho}<0.0068$,
\eqref{eq:shift}--\eqref{eq:loads} bound the width by
\begin{equation}\label{eq:classicmain}
 1.0142 U x^{-p}
 \left(\frac{M_U+0.0068N_U}{33L}+\frac{1.044}{33}P_U+1.076\right),
\end{equation}
where $E/L<0.044$ and $L\ge0.029029 U^d$.

As in Section~\ref{sec:count}, use the latest schedule and charge
positions in $[aS,1.7046S]$. Indeed, for a group in $P_U$ we have
$z\ge U/1.00041\ge0.9992 S$ and all its positions are at most
$1.00041V\le1.7046S$. In units $x^{-p}n^\beta$ the $M_U$ term costs
at most $1.059$ per main position. The first occurrence of each
group in $P_U$ costs at most
$1.0142\cdot1.044\cdot1.00041/(33\cdot0.977)<0.0329$ per group
position. Repeats have total weight at most one per epoch, so
together with the constant term they cost at most $1.13Ux^{-p}$.
Including $N_U$, the leading charge is at most
$\max(1.059,1.0263+0.0329)+0.0068\cdot1.059<1.0665$.
Integration as in \eqref{eq:lead} bounds its normalized sum by
$1.0665(0.7745-(v-1)_+/p)$.

Write $w=\max(1,v)$, so $S\ge m w^{-1/p}$.
The epoch lengths are at least $0.006999U$, giving normalized error
\[
 \frac{1.13}{0.006999}(1.705-a)S^{-\beta}
 \le0.0308(1.705-a)w^{\beta/p}
 \le0.0218-0.018(v-1)_+ .
\]
For the last step, on $1\le v\le2$ differentiate
$0.0308(1.705v^{\beta/p}-v)$. Its derivative is below $-0.018$.

Each full group interval $\mathcal S_z$ has length at least $0.021999z^d$
and upper endpoint at most $1.000005z$. Hence
$2/z\le91\int_{\mathcal S_z}u^{-1-d}\,du$. Fewer than $200$ groups are
shortened, since their epochs lie in $[0.992S,1.705S]$ and have
length at least $0.006999\cdot0.992S$. Integrating gives
\begin{align*}
 x^\beta\sum_z 2/z
 &\le (91/d)S^{-\rho}(a^{-d}-1.693^{-d})+401 S^{p\beta-1}\\
 &\le0.1123(a^{-d}-1.693^{-d})w^{\rho/p}+0.0001\\
 &\le0.0341-0.023(v-1)_+ .
\end{align*}
On $1\le v\le2$ the negative derivative of the middle line is at least
$0.1123(\beta 2^{-p}+1.693^{-d}(\rho/p)2^{\rho/p-1})>0.023$.
Now $1.0665\cdot0.7745+0.0218+0.0341<0.882$ and
$1.0665/p+0.018+0.023>0.845$, proving \eqref{eq:fP}.

\subsection{Endpoint Gaps and Completion}\label{sec:classicends}
Within a block $D_0\le U<2D_0$ the primary rectangles divided are
disjoint, since a piece cannot need a second division and returned
ends come only from initial gaps. All are contained in the free
region of area at most $C/D_0$ at the start of the first epoch in
the block. The subdivision cost is at most
\[
 \sum_{D_0=m,2m,\ldots}\frac{C(2D_0)^\beta}{0.00002D_0}
 =\frac{C2^\beta m^{-d}}{0.00002(1-2^{-d})}<0.00174 .
\]
Thus the current primary semiperimeter, the heights of all main
rows cut so far and the sum of initial short sides together are at
most $C_0+0.00174\le0.00616$. In the forest of
Section~\ref{sec:endpoints}, initial gaps take the place of
first-stage gaps. Its total root height satisfies
\[
 T\le0.00616+2.020(m^{-p}+m^{-\beta}/\beta)<0.0074 .
\]

For the new split range use
$A=[0.1999,0.4601]\cup[0.5399,0.8001]$.
The bound \eqref{eq:local} holds with $2.52T$ on the right.
To see this, apply the recurrence of Lemma~\ref{lem:local} with
the following parameters. An unsplit end contributes zero. For a
split end,
$a+b\le1.2$, $0.20\le a/(a+b)\le0.46$ and $a,b\le0.96$.
Replace $1.18$ by $1.2$ in \eqref{eq:childcap}, using
$1-2.000001m^{-\beta}>0.999$. Keep $P=10^8$, $d_0=P/10$ and the same
stopping rule. Use
\[
 Q=200,\quad d_{j+1}=\lceil51d_j/50\rceil,\quad
 0\le k\le240,\quad 1\le i,i'\le192 .
\]
Cap $K_i$ at $240$ with $K_1=240$. In \eqref{eq:pairs} retain
$i+i'\le k+1$ and replace the two ratio tests by
\[
            540(i-1)\le460i',\qquad 200(i'-1)\le800i.
\]
Again $\lceil192d_j/Q\rceil\le d_{j-1}$ for $0<j<J$.
The recurrence \eqref{eq:branch} with these tests gives
\[
 J=385,\qquad D_{J,240}=203786606,\qquad
 \max_{0\le j\le J}D_{j,240}=251373701<2.52P .
\]
The last row is a fixed row. The same induction on the number of
rows proves the claimed bound.

Use the grid in Section~\ref{sec:grid} with $V(h)=h^{-\beta}$,
forbid cells of mass greater than $0.0734/101$ and maintain a
maximum of $0.0735/101$. For candidate heights $V(h)\ge5000$,
so $0.9999<h/y<1.0001$ in the same cell and $y/e\in A$ for
its old atoms. The two branches meet disjoint cells. As before the
total excluded length is at most
\[
 \frac{1.011}{0.0734}\int_{y/e\in A}(y/e)\,d\mu(y)
 \le\frac{1.011\cdot2.52\cdot0.0074}{0.0734}<0.26 .
\]
Both new masses together are at most
$2\cdot0.1998^{-\beta}(1.0004/m)^{1-p\beta}<6\cdot10^{-7}<0.0001/101$.
Thus $x^\beta\fe(x)\le1.0004^\beta\cdot0.0735<0.074$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:cont}]
By \eqref{eq:init} and \eqref{eq:fP}, adding the endpoint term
gives $0.887+0.074$ for $x\le Y/2$ and at most
$0.005+0.882+0.074$ above $Y/2$, since the slopes cancel.
This restores \eqref{eq:classicinv} after each completed row.

Before a main cut every waiting gap has group $z\ge V$.
Using only the indices in $A(z)$, we have
\[
 \sum_{\substack{i\ge V\\H\in I_i}}i^{-1-d}
 \ge0.977z^d(1.00041z)^{-1-d}\ge0.976H .
\]
Consequently
\begin{equation}\label{eq:area}
 \sum_{\mathrm{waiting}} WH
 \le\frac1{0.976}\sum_{i\ge V}i^{-1-d} F(i)
 \le\frac{0.961}{0.976}(V^{-1}+V^{-2}).
\end{equation}
The unplaced area is at least $A_{\lceil1.008U\rceil}\ge1/(1.008U+2)$.
Since $V\ge1.00699U$, the primary area exceeds
$0.014/U>2\cdot0.00616/U$. Thus a primary short side exceeds $2/U$.
The induction of Section~\ref{sec:finish} now applies to the given
finite record. Returning a row end changes only the primary family,
and its semiperimeter has already been included in $C_0$.
\end{proof}

\section{Starting Earlier with Prescribed Gaps}\label{sec:bridge}
We now ask when the tiles preceding $m$ can be placed without
disturbing any prescribed gap. We use the packets of
Section~\ref{sec:first} with the parameters of Section~\ref{sec:prescribed}.
In case~I the initial gaps may have more of their width in the same
height interval. Case~II allows a longer first stage and a larger
initial cost. Put
\begin{equation}\label{eq:q}
 f(b)=m^{-p}(m/b)^t,\qquad
 \eta(b)=
 \begin{cases}
 \eta_0& b<m/2,\\
 0.990& b\ge m/2 .
 \end{cases}
\end{equation}
Choose one column of the following table throughout the construction.
\begin{center}
\begin{tabular}{lcc}
 & I & II\\ \hline
Maximum ratio $R$ of $m$ to $N$ & $500$ & $640$\\
Exponent $t$ & $1.25$ & $1.218$\\
Early packet coefficient $\eta_0$ & $0.964$ & $0.953$\\
Upper bound $c_0$ on $C_0+S_0$ & $0.00015$ & $0.00036$
\end{tabular}
\end{center}

\begin{theorem}\label{thm:bridge}
Let $m\ge5\cdot10^{11}$ and $m/R\le N<m$ be integers. Use the tiles
of Theorem~\ref{thm:main} and the starting regions of
Theorem~\ref{thm:cont} with total area $A_N$. Suppose $H\le1/m$ for
all initial gaps and $C_0+S_0\le c_0$. In case I assume
\begin{equation}\label{eq:old}
 x^\beta F_0(x)\le
 \begin{cases}
 0.887 & m\le x\le 1/(2f(N)),\\
 0.040 & 1/(2f(N))<x\le m^p/2,\\
 0.003 & x>m^p/2 .
 \end{cases}
\end{equation}
In case II assume $x^\beta F_0(x)\le0.002$ for all $x\ge m$.
Then the tiles $R_n$, $n\ge N$, fit. The tiles with $N\le n<m$
can be placed in increasing order in strips cut from the original
primary rectangles, leaving all initial and newly created gaps
untouched until the transition at $m$.
\end{theorem}

\begin{proof}
Use the rule of Section~\ref{sec:first} with \eqref{eq:q} and
primary short side $w>1.25/N$. In particular each packet beginning
at $b$ uses a common height $H_b=r_b+f(b)$ up to the first row
start at or beyond $b+\lceil\eta(b)b^2f(b)\rceil$ or the end of the
block. Set aside all nonempty row ends. All estimates up to the transition hold for every prefix
of the block ending at a completed row.

\paragraph{Size and shape.}
For $u=b/m\in[1/R,1]$ the following bounds follow by taking
the appropriate endpoints in $m$ and $u$.
\begin{center}
\begin{tabular}{lcc}
 & I & II\\ \hline
 $bf(b)=m^{-\beta}u^{1-t}$ & $<0.000901$ & $<0.00078$\\
 $mf(b)=m^{-\beta}u^{-t}$ & $<0.451$ & $<0.499$\\
 $b^{3/2}f(b)=m^{1/2-\beta}u^{3/2-t}$ & $>28.46$ & $>21.77$\\
 $b^2f(b)^p=m^\rho u^{2-pt}$ & $>133$ & $>92.8$\\
 $b^{-1} f(b)^{-d}=m^{-\beta^2}u^{td-1}$ & $<0.165$ & $<0.196$
\end{tabular}
\end{center}
When $b\ge m/2$ the third and fourth quantities exceed $110$ and
$904$, respectively, in both cases. Also $b^2 f(b)>600\,000$
and $1/b<H_b<1.001/N$. A row start $i$ in the packet satisfies
$i<1.0009b$. Its short side is at most $\sqrt{A_i}\le C/\sqrt b$,
so as in Lemma~\ref{lem:packet} it uses at most $1.002\sqrt b$ tiles.
The packet size divided by $b^2f(b)$ is therefore at most
\[
 \eta(b)+\frac{1.002036}{b^{3/2}f(b)}
 \le\max\left\{0.964+\frac{1.002036}{28.46},
 0.953+\frac{1.002036}{21.77},0.990+\frac{1.002036}{110}\right\}
 <0.9993 .
\]
Here $b^{-1/2}<0.000036$. Consequently $n+1\le1.001 b$ and for
$n=b+j$ the new gap satisfies
\[
 f(b)\le g_n\le f(b)+(j+1)/b^2<2f(b)<1/m\le w_n,
 \qquad w_ng_n^{-d}<0.1995 .
\]
It incurs no surcharge in $C_0$.

\paragraph{Height sum.}
In a packet prefix of length $\ell$ the average of $j+1$ is
$(\ell+1)/2$. Since $(1+0.9993/2+1/1\,200\,000)1.001^{1.25}<1.502$,
the sum of $g_n$ over every prefix of the block is at most
$1.502$ times the corresponding sum of $f(n)$. Hence
\begin{equation}\label{eq:blockmass}
 \sum g_n\le1.502\left(f(N)+m^{-\beta}
                      \frac{R^{t-1}-1}{t-1}\right)
 <\begin{cases}0.004267&\text{in I},\\0.004055&\text{in II}.\end{cases}
\end{equation}

\paragraph{Distribution of the new gaps.}
Write $G(x)=\sum_{g_n\in I_x} w_n$ for the partial record of this
block. It vanishes for $x\le1/(2f(N))$. Put $v=m^p/x$ and
$c=m^{t-p}$, so $f(b)=cb^{-t}$. A contributing packet satisfies
\[
 (cx/1.0004)^{1/t}\le b\le\min\{m,(2cx)^{1/t}\}.
\]
By \eqref{eq:diff} at most $1.001^2 b^2x^{-p}+2$ indices of the
packet contribute. We have $b^2x^{-p}\ge b^2 f(b)^p/1.0004^p$,
which exceeds $132$ in I and $92$ in II. Thus the width is at most
$D_* b x^{-p}$ with $D_*=1.0172$ in I and $1.024$ in II. For $v<2$
we have $b\ge m/(2\cdot1.0004)^{1/t}>m/2$, so $b^2x^{-p}>900$
and $D_*=1.0043$ suffices in both cases.

As in Lemma~\ref{lem:G}, the intervals
$[b,b+\eta(b)b^2f(b))$ are disjoint, and the integral of
$1/(y f(y))$ over each is at least $\eta(b)b$.
Enlarging the upper limit on $b$ by a factor of $1.001$ gives
\begin{equation}\label{eq:profile}
 x^\beta G(x)\le\frac{D_*}{\eta_* t}
   \left(1.001^t\min(v,2)-1/1.0004\right)_+ ,
\end{equation}
using any common lower bound $\eta_*$ for the contributing packets.
For $v\ge2$ take $\eta_*=\eta_0$. This gives less than $0.847$ in I
and $0.885$ in II. For $v<2$ take $\eta_*=0.990$ to obtain at most
$0.002+0.834(v-1)_+$ in either case. Thus $F_0+G$ satisfies
\eqref{eq:init} throughout the block.

\paragraph{Availability.}
Before a new row, let $J$ be the sum of the heights of the previous
rows. Each previous end has width less than its own row height.
If all remaining bodies have short side at most $1.25/N$, the bodies
and ends have combined area at most
\[
 (1.25/N)(S_0-J)+(1.001/N)J\le1.25S_0/N .
\]
In I the area of all initial and new gaps is less than $0.910/m$
by \eqref{eq:area} applied to $F_0+G$ with lower limit $m$ and
bound $0.887$. In II the initial gaps contribute at most
$0.002(m^{-1}+m^{-2})/0.976<0.003/m$, and by summation by
parts as in \eqref{eq:first-area} the new gaps contribute at most
$1.502 f(N)(1/N+1/t)<0.616/m$.
Since $S_0\le c_0/2$, in the two cases respectively the free area
times $m$ is at most
\[
 0.910+1.25\cdot500\cdot0.000075,\qquad
 0.619+1.25\cdot640\cdot0.00018 .
\]
Both are below $1/(1+1/m)\le m A_m$, a contradiction.

\paragraph{Transition.}
Return the nonempty ends to the primary family. The resulting
semiperimeter is at most $S_0$ plus the sum of the end widths.
Each strip cut subtracts its height, and returning a nonempty end
adds that height and its width. An empty end adds nothing.
All but the last end have widths summing to at most $S_0$.
The final strip has width at most $\sqrt{1.001 C/m}$ because its
last tile is $m-1$. The new cost is therefore at most
\[
 C_0+S_0+\sqrt{1.001 C/m}+\sum g_n <0.00442
\]
by \eqref{eq:blockmass}. The remaining area is exactly $A_m$,
so Theorem~\ref{thm:cont} completes the packing.
\end{proof}

With no initial gaps the two choices $m=500N$ and $m=640N$ allow
$N\ge10^9$ with $S_0\le0.000075$ and $N\ge781\,250\,000$ with
$S_0\le0.00018$, respectively. For these inputs Theorem~\ref{thm:main} gives stronger bounds.
The purpose of Theorem~\ref{thm:bridge} is to control which
gaps may be left untouched until index $m$.

\section{How Far Can One Postpone the Gaps?}\label{sec:obstruction}
In Sections~\ref{sec:obstruction}--\ref{sec:remaining} we specialize to $w_n=1/n$ and
$r_n=1/(n+1)$, so $A_m=1/m$. We keep $p=1.318$ in the continuation test.
Could one reach $N=1$ by varying the row heights while retaining
a separate gap below each tile until index $m$? We show that the
hypotheses of Theorem~\ref{thm:cont} preclude this strategy for
every choice of the function $f$ in \eqref{eq:q}. The argument
bounds the sum of the widths of the retained gaps by integrating
their demand over all eligible indices. Write $B(x)$ for the right side of
\eqref{eq:init} multiplied by $x^{\beta}$, extended to real $x\ge m$.
Let $Y=m^p$.

\begin{lemma}\label{lem:integral}
For any configuration satisfying the hypotheses of
Theorem~\ref{thm:cont} and any
real $L\ge Y$,
\begin{align}
 \sum_{m\le i\le L} i^{-d}F_0(i)
 &\le \frac{0.887}{m}+0.887\log\frac{Y}{2m}
        +0.005\log\frac{2L}{Y}+0.845(1-\log2)
        =:\Psi(L).\label{eq:DL}
\end{align}
Each initial gap whose entire set of eligible indices
$\{i\ge m:H\in I_i\}$ lies in $[m,L]$ contributes at least
$0.999 W$ to the left side.
\end{lemma}
\begin{proof}
The sum is bounded by $\sum_{m\le i\le L} B(i)/i$. The function
$B(x)/x$ is nonincreasing, including at $Y/2$. Bound the sum by
the first term plus the integral. The transition term contributes
\[
 0.845\int_{Y/2}^Y (Y/x-1)\,\frac{dx}{x}
      =0.845(1-\log2).
\]
For the other assertion, put $s=1/H\ge m$. The bracket calculation
in Section~\ref{sec:classicschedule}, now for a single height, shows that every
integer in
\[
 [s+1.0001s^d,\ s+1.9997s^d]
\]
is eligible. Indeed $iH\ge1+1.0001s^{-\beta}$ at the lower end,
and the upper comparison is unchanged. The sum of $i^{-d}$ on
this interval is at least
$(0.9996-s^{-d})(1.00041)^{-d}>0.999$.
\end{proof}

\begin{theorem}[Separate Gaps]\label{thm:lower}
Suppose a packing of the block $N\le n<m$ leaves one rectangle
of sides $1/n$ and $g_n\in(0,1/n]$ per tile, with disjoint interiors.
Suppose each of these rectangles is retained as a separate primary
rectangle or initial gap in an application of Theorem~\ref{thm:cont}.
Then
\[
                 N>1.53\,m^{0.7085}>2.97\cdot10^8.
\]
\end{theorem}

\begin{proof}
The sum of $1/n$ over the pieces designated primary is at most
$S_0\le0.00442$. For any piece designated an initial gap and any
eligible $i\ge Y$, we have
\[
                1/m<1/n\le F_0(i)\le0.005 i^{-\beta}.
\]
Thus all eligible indices lie below $L=(0.005m)^{1/\beta}$, which exceeds
$Y$ for the stated $m$. By Lemma~\ref{lem:integral} and integration
of the harmonic sum,
\begin{align*}
 \log(m/N)&\le\sum_{n=N}^{m-1}\frac1n
        \le0.00442+\frac{\Psi((0.005m)^{1/\beta})}{0.999},\\
 \Psi(L)&=c\log m+0.845-1.727\log2+
       (0.005/\beta)\log(0.005)+0.887/m\\
 &<0.2912\log m-0.435,
\end{align*}
where $c=0.887\beta+0.005(1/\beta-p)<0.2912$.
Now $1-0.2912/0.999>0.7085$ and
$0.435/0.999-0.00442>\log1.53$.
\end{proof}

At $m=5\cdot10^{11}$, case I of Section~\ref{sec:bridge}
starts at $10^9$, within a factor $3.37$ of this lower bound for
the specified class. At $m=10^{13}$, the same test would force
$N>2.48\cdot10^9$ if all the individual gaps were retained.
This comparison is specific to \eqref{eq:init}. It gives no lower
bound on the starting index in Theorem~\ref{thm:main}. Indeed, at
$N=3\cdot10^8$ that construction changes stages at $1.05\cdot10^{11}$,
below the range of Theorem~\ref{thm:cont}, and uses a different
width estimate.
\subsection{A Test Invariant under Rectangular Subdivision}
The preceding argument counts a particular collection of gaps.
We next give a condition that depends only on the free region
$\Omega$ left by the prefix.
Call a measurable set $D\subseteq\Omega$ \emph{restricted to height $h$}
if every rectangle in $\Omega$ whose interior meets $D$ has short side
at most $h$. Here we allow all orientations.

\begin{lemma}\label{lem:restricted}
For disjoint measurable sets $D_j$ restricted to heights $h_j$, any
finite or countable rectangular packing of $\Omega$ covering it up to a
null set satisfies, for every $b>0$,
\begin{equation}\label{eq:weight}
 \sum_j\frac{|D_j|}{\max(b,h_j)}
 \le\sum_{W,H}\frac{WH}{\max(b,H)} ,
\end{equation}
where $W\ge H$ are the sides of its rectangles. Also, if $h_j\le a$
for all $j$ and the packing consists of the actual tail $R_n$, $n\ge m$,
then
\[
        \sum_j |D_j|\le\frac{1}{\max\{m,\lceil 1/a\rceil-1\}}.
\]
\end{lemma}
\begin{proof}
Fix a packing rectangle of sides $W\ge H$. If its interior meets
$D_j$, then $H\le h_j$. The portions of the $D_j$ in this interior
are disjoint and have total area at most $WH$. Their contribution
to the left side of \eqref{eq:weight} is therefore at most
$WH/\max(b,H)$. Sum over the rectangles. Their boundaries form
a null set since there are at most countably many rectangles.

For the second assertion only tiles with $1/(n+1)\le a$ can
contribute. Their indices start at $\max\{m,\lceil1/a\rceil-1\}$,
and their areas telescope.
\end{proof}

\begin{proposition}\label{prop:total}
Suppose $\Omega$ admits a rectangular decomposition satisfying the
hypotheses of Theorem~\ref{thm:cont} at index $m$. Then every family
of pairwise disjoint measurable sets $D_j\subseteq\Omega$, each
restricted to height $h_j$ as in Lemma~\ref{lem:restricted}, satisfies
\begin{equation}\label{eq:cost}
 \sum_j\frac{|D_j|}{\max(m^{-2},h_j)}
      <\frac{0.285476}{0.999}\log m-0.342.
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{eq:weight} to the starting regions with $b=m^{-2}$.
The primary rectangles contribute at most $0.00442$.
For initial gaps with $H\ge b$ eligibility implies $i\le1.0004m^2$.
Their total width is at most $\Psi(1.0004m^2)/0.999$, where
\[
 \Psi(1.0004m^2)=0.285476\log m+0.845-1.727\log2+
             0.005\log(1.0004)+0.887/m .
\]
For $H<b$, use the proof of \eqref{eq:area} with indices
$i\ge m^2$, since $1/H>m^2$ and all $i\in A(z)$ exceed $1/H$.
After division by $b$ this costs at most
$0.005(1+m^{-2})/0.976$. Adding gives \eqref{eq:cost}.
\end{proof}

\begin{corollary}[Blocked Gaps]\label{cor:blocked}
For some or all of the indices $N\le n<m$, suppose that there are
disjoint open gaps of width $1/n$ and height $h_n\ge m^{-2}$.
Both horizontal sides of each gap are blocked by tiles or the outer
boundary, so that no rectangle interior in $\Omega$ can cross them.
Vertical sides may be open. Let $J$ be the set of these indices.
If
\[
 \sum_{N\le n<m,\ n\notin J}1/n+4\sum_{n\in J}h_n\le0.04,
\]
then a transition via Theorem~\ref{thm:cont}, even after arbitrary
rectangular repartition of $\Omega$, requires
$N>1.35\,m^{0.7142}>3.05\cdot10^8$.
\end{corollary}
\begin{proof}
Remove width $2h_n$ at each vertical side of each gap, taking the
core empty if necessary. An interior point of a rectangle of short
side $H>h_n$ in a nonempty core would be an interior point of a
square in that rectangle of side $u\in(h_n,\min(H,1.1h_n))$.
Choose the square by taking subintervals along the two axes of the
rectangle. Its diameter is less than $2h_n$, so it cannot reach the
vertical sides. Its vertical projection has length at least $u$ in
every orientation, forcing it through a blocked side.

Thus each core is restricted to height $h_n$ and contributes
$(1/n-4h_n)_+$ to \eqref{eq:cost}. The sum is at least
$\log(m/N)-0.04$. Use $1-0.285476/0.999>0.7142$ and
$\exp(0.342-0.04)>1.35$.
\end{proof}

\section{A Necessary Condition for the Full Problem}\label{sec:slices}
We now derive a necessary condition for extending a finite packing,
without imposing any rule on the continuation. Call the tiles placed so far the \emph{prefix}. On a line through
the square, the prefix leaves intervals of various lengths. Each subsequent
tile can meet the interior of at most one such interval. The total
length missed by the next block of tiles, integrated over all parallel
lines, cannot exceed the area left after that block.
Together these observations give a test on the prefix alone.
Fix integers $K\ge m\ge2$. In a packing of $R_1,\ldots,R_{m-1}$
in the unit square, take lines with unit normal
$u_\theta=(\cos\theta,\sin\theta)$ and offset $s$.
On almost every line meeting the square, the prefix cuts out $k$
intervals, leaving $k+1$ intervening lengths $a_j$, including both
outer lengths. \emph{Keep the zero lengths} when tiles touch each
other or the boundary. Define
\[
 \mathcal C_\theta(m,K)=\int\sum_{j=1}^{k+1}(1-Ka_j)_+\,ds ,
 \qquad
 \Delta(m,K)=\sum_{n<m}\sigma_n-\sum_{m\le n<K}\sigma_n,
 \quad \sigma_n=\frac1n+\frac1{n+1}.
\]
Here $(t)_+=\max(t,0)$. A gap of length zero contributes one.
A gap of length $1/(2K)$ contributes one half, and a gap of length
at least $1/K$ contributes zero. We integrate over the projection
of the square onto $u_\theta$.
For axis-parallel tiles, $\mathcal C_0+\mathcal C_{\pi/2}$ counts each
contact once, with weight equal to its length. For a positive separation $a<1/K$ the weight per unit of projected
length is $1-Ka$.

\begin{theorem}\label{thm:slice}
If the prefix can be extended through $R_{K-1}$ in the unit square,
then even with arbitrary orientations,
\begin{equation}\label{eq:slice}
 \frac12\int_0^\pi \mathcal C_\theta(m,K)\,d\theta
 \ge \Delta(m,K)+2-\pi/2 .
\end{equation}
If the packing through $R_{K-1}$ is axis-parallel, then
$\mathcal C_0(m,K)+\mathcal C_{\pi/2}(m,K)\ge \Delta(m,K)$.
\end{theorem}
\begin{proof}
Let $w_n(\theta)$ and $w_{\rm box}(\theta)$ denote projection lengths
on $u_\theta$. Integrating $k+1$ over the offsets gives
$w_{\rm box}+\sum_{n<m}w_n$, since a convex tile cuts out a single
interval on almost every line meeting it. Each intervening interval that meets the
interior of a tile of index $m\le n<K$ costs at most one in
$\sum_j\min(1,Ka_j)$. A tile meets at most one such interval on
almost every line. The other intervals cost at most $K$ times their total
length. Their integrated length is at most the remaining area $1/K$.
Subtracting these two upper bounds from the integrated count
and using $(1-Ka)_+=1-\min(1,Ka)$ gives
\[
 \mathcal C_\theta(m,K)\ge w_{\rm box}(\theta)+
  \sum_{n<m}w_n(\theta)-\sum_{m\le n<K}w_n(\theta)-1 .
\]
For a rectangle with sides $a,b$ whose first side makes angle $\phi$
with the horizontal, the projection length is
$a|\cos(\theta-\phi)|+b|\sin(\theta-\phi)|$. Each absolute
trigonometric factor has integral $2$ over $[0,\pi]$. Thus half the
integral of the projection length equals $a+b$. This is Cauchy's
perimeter formula for a rectangle.

Integrating the inequality and dividing by two gives $2$ from the
unit square and $-\pi/2$ from the constant term. For axis-parallel
rectangles the two coordinate projections also sum to $a+b$.
Adding the inequalities in these two directions gives $2-2=0$
from the square and the constant term together.
\end{proof}

\subsection{How Much Contact Is Forced?}
Let $1<\alpha<2$ be fixed, take $K=\lfloor m^\alpha\rfloor$, and
write $H_j=\sum_{i=1}^j1/i$. Then
\begin{align*}
 \Delta(m,K)&=2(H_{m-1}+H_m)-(H_{K-1}+H_K)-1\\
       &=2(2-\alpha)\log m+2\gamma-1+o(1),
\end{align*}
where $\gamma$ is Euler's constant. This lower bound diverges for
each fixed $\alpha<2$. It tests the distribution of free lengths
on lines through the prefix.

For a numerical example take $\alpha=p=1.318$ and $m=5\cdot10^{11}$.
The coefficient of $\log m$ is $1.364$ and
\[
   1/K<3.81\cdot10^{-16},\qquad \Delta(m,K)>36.88.
\]
Indeed $H_{m-1}\ge\log m+H_{100}-\log101>\log m+0.572$,
and $\sum_{m\le n<K}\sigma_n\le2\log(K/m)+2/m$.
Thus $\Delta(m,K)\ge 2d\log m+0.144-1/m>36.88$.
The left side of \eqref{eq:slice} exceeds $37.30$ even when arbitrary
rotations are allowed.

For general $1<\alpha<2$ in the axis-parallel case, the integrated count of all intervening
intervals in the two directions, including those of length zero, is
$2+\sum_{n<m}\sigma_n$. Since each term $(1-Ka_j)_+$ is at most one,
the fraction of these intervals, by integrated count, with separation
less than $1/K$ is at least
\[
  \frac{\Delta(m,K)}{2+\sum_{n<m}\sigma_n}=2-\alpha+o(1).
\]
At $\alpha=1.318$ the lower limit of the fraction is at least $0.682$.
This counts exact contacts as well as positive gaps. It does not
imply a lower bound on the number of exact contacts alone.

\paragraph{Scope of the test.}
Section~\ref{sec:obstruction} bounds the widths of gaps that satisfy
one particular continuation criterion.
Theorem~\ref{thm:slice} accounts for the full projected widths of
\emph{all} tiles from $m$ to $K-1$ and allows the area $1/K$ to be
distributed freely. The test is necessary even if the continuation
has no rows. Its inputs are the coordinates of the prefix alone.

\subsection{A Test before Choosing the Free Rectangles}
At a transition, the slice test can be strengthened without knowing
how the free region will be decomposed. Put
\[
  L_m=2+\sum_{n<m}\sigma_n,\qquad
  \overline{\mathcal C}(m,K)=\frac12\int_0^\pi
       \mathcal C_\theta(m,K)\,d\theta .
\]
Thus $L_m$ is the integrated count of all intervening intervals with
the same angular normalization, including zero lengths.

\begin{proposition}\label{prop:slicetrans}
If the free region after $R_1,\ldots,R_{m-1}$ admits any decomposition
satisfying Theorem~\ref{thm:cont}, then
\begin{equation}\label{eq:transitiontest}
 L_m-\overline{\mathcal C}(m,m^2)
 \le 0.00442+\frac{\Psi(1.0004m^2)}{0.999}
       +\frac{\pi}{2}\frac{0.005(1+m^{-2})}{0.976},
\end{equation}
where $\Psi$ is given by \eqref{eq:DL}.
For $m=5\cdot10^{11}$ the right side is below $7.36$ and
$L_m>56.01$. Consequently more than $86.8\%$ of the intervening
intervals, by integrated count, must have length below
$4\cdot10^{-24}$, including exact contacts.
\end{proposition}
\begin{proof}
Use the proof of Theorem~\ref{thm:slice}, now charging intervals
that meet primary rectangles or initial gaps of height $H\ge m^{-2}$
to projections of those rectangles. After integration they cost
at most their combined semiperimeter. All primary semiperimeters and
initial short sides together cost at most $C_0$. The long sides of
the indicated gaps cost at most $\Psi(1.0004m^2)/0.999$ by
Lemma~\ref{lem:integral}. The remaining intervals cost at most $m^2$
times the area of the thinner gaps in each direction, giving the last
term of \eqref{eq:transitiontest} by the proof of
Proposition~\ref{prop:total}. The numerical claim follows using
$\pi<22/7$ and the harmonic bounds above. Each interval of length
at least $m^{-2}$ costs one on the left of \eqref{eq:transitiontest}.
\end{proof}

For a transition using only primary rectangles with total
semiperimeter $S$, the same proof gives
$L_m-\overline{\mathcal C}(m,K)\le S$ for every $K$.
Letting $K$ tend to infinity bounds the integrated count of
\emph{positive} intervals by $S$, by monotone convergence.
In particular, a direct application of Theorem~\ref{thm:main} after
$3\cdot10^8-1$ reciprocal rectangles would require this count to
be at most $0.000585$. This explains the interest in a continuation
theorem that treats thin gaps separately.

\section{The Remaining Problem}\label{sec:remaining}
One approach to packing the full sequence allows a small excess of
area over one. Paulhus~\cite{Paulhus} combined a finite computation
with an estimate for the remaining tiles. Jo\'os~\cite{Joos} found
a gap in the proof and gave new bounds. Grzegorek and
Januszewski~\cite{GJ} supplied the missing argument for the cases
used by Paulhus.

Another approach keeps the unit square and packs a finite prefix.
Zhu and Jo\'os~\cite[\S2.1]{ZJ} report a packing of the first
$1.35\cdot10^{11}$ reciprocal rectangles in the unit square.
The next index, $N=135\,000\,000\,001$, exceeds the threshold in
Theorem~\ref{thm:main}. To apply that theorem we would still need
to divide the remaining region into rectangles of total
semiperimeter at most $0.000585$.

Why does the remaining area $1/N$ give no such guarantee?
Consider a strip of length $1$ and width $1/N$ in the unit square.
Every rectangle inside this strip has short side at most $1/N$,
even if rotated. Its area is at most its long side divided by $N$.
Thus the long sides in any rectangular decomposition of the strip
sum to at least one. To use Theorem~\ref{thm:main} we need more
information about the actual region left by the prefix.
The alternative test in Theorem~\ref{thm:cont} requires bounds on
the gap heights and applies only from $m=5\cdot10^{11}$ onwards.

The proof of Theorem~\ref{thm:lower} quantifies how much of the prefix
can retain separate gaps. At a transition satisfying Theorem~\ref{thm:cont},
let $J\subseteq\{1,\ldots,m-1\}$ consist of indices having a distinct
retained rectangle of long side $1/n$ as in Theorem~\ref{thm:lower}.
Then
\[
 \sum_{n\in J}\frac1n\le0.00442+\frac{\Psi((0.005m)^{1/\beta})}{0.999}.
\]
At $m=5\cdot10^{11}$ this is less than $7.43$, whereas
$\sum_{1\le n<m}1/n>26.93$. Thus more than $19.50$ units of
harmonic weight must come from outside this class. This estimate
does not require a choice of packet size or a power law for the rows.

\paragraph{Earlier service in the construction.}
In case I of Theorem~\ref{thm:bridge} take $N=10^9$, $m=5\cdot10^{11}$.
The first stage leaves
$499\,000\,000\,000$ gaps under tiles. For every
$10^9\le n<5\cdot10^9$, its packet start satisfies $b\le n$, so
\[
 g_n\ge f(b)\ge f(5\cdot10^9)
     =(5\cdot10^{11})^{-1.318}100^{5/4}>1.20\cdot10^{-13}.
\]
All four billion of these gaps receive inherited rows with indices
below $1.00041/(1.20\cdot10^{-13})<8.34\cdot10^{12}$, by
\eqref{eq:common}. Filling a row creates smaller gaps, which are
handled in later epochs.

Could we instead keep just these four billion gaps intact as separate
rectangles until a transition at $m'=10^{13}$? Each has short side
$g_n>1/m'$, so Theorem~\ref{thm:cont} would require us to count each
as a primary rectangle. Each long side is $1/n>1/(5\cdot10^9)$.
Together these sides alone would contribute more than $4/5$ to
$S_0$, whereas the theorem requires $S_0\le C_0\le0.00442$.
This argument uses the heights of these particular gaps.
Theorem~\ref{thm:lower} treats the separate gaps of an entire
block without needing this lower bound on their heights.

It remains to construct a prefix in the unit square whose complement
satisfies the hypotheses of Theorem~\ref{thm:main}, \ref{thm:cont},
\ref{thm:bridge} or Proposition~\ref{prop:robust}. The slicing
inequality supplies a necessary condition for such a prefix.
Whether the full sequence fits in the unit square remains open here.

\section{Numerical Verification}\label{sec:verification}
The computer-assisted part of the proof consists of two finite
tables and a set of scalar inequalities. The tables use the same
recurrence with different parameters. Appendix~\ref{sec:robust} reuses
the table of Section~\ref{sec:classicends}. Each certificate program
calls the corresponding table constructor and then checks every entry
by a separate scan of the height intervals, including the unbounded
interval.
\begin{center}
\begin{tabular}{lrr}
& Lemma~\ref{lem:local} & Section~\ref{sec:classicends}\\ \hline
Entries & $766\cdot473=362\,318$ & $386\cdot241=93\,026$\\
Largest entry in units $10^{-8}$ & $272293196$ & $251373701$\\
Bound used & $2.73$ & $2.52$
\end{tabular}
\end{center}
Run the checks with Python~3 in the \texttt{anc/} directory of
the source archive. For the first table run
\texttt{check\_endpoint\_certificate.py}.
It calls \texttt{check\_endpoint\_tree.py} to construct the table.
For the second table run \texttt{check\_classic\_certificate.py}.
It constructs the table by calling \texttt{check\_classic\_tree.py}.

The script \texttt{check\_bounds.py} checks the scalar inequalities
in Sections~1--7. The script \texttt{check\_classic\_bounds.py} covers
the remaining sections and the appendix. They report $140$ and $271$
checks, respectively. The two scripts bound each quantity between
rational numbers.
They reduce logarithms to $[1,2]$, bound the remainder in the series
for $2\operatorname{arctanh}((x-1)/(x+1))$ geometrically and
evaluate exponentials by range reduction and outward rounding.
All comparisons use integers or rational numbers. The six programs
use only the Python standard library. They do not enumerate packings.
The geometric arguments and infinite induction have not been
formally verified.

\appendix
\section{Larger Independent Perturbations}\label{sec:robust}
The intervals of length $1/(n(n+1))$ in Theorem~\ref{thm:main}
force the heights to be nonincreasing. For much later tails we can
allow errors of order $n^{-13/10}$ in both coordinates, even when
neither sequence of side lengths is monotone. We define the windows
using nominal heights and bound the effect of the perturbations
when counting the actual gaps.

\begin{theorem}\label{thm:robust}
Let $m\ge10^{100}$ be an integer. For each $n\ge m$ put
$\bar r_n=1/(n+1)$ and assume
\[
 \max\{|w_n-\bar r_n|,|r_n-\bar r_n|\}\le n^{-13/10}.
\]
Any finite or countable family of rectangles of total area
$A_m=\sum_{n\ge m} w_nr_n$ and total semiperimeter at most
$0.000025$ admits a packing of all these tiles. In particular a
single rectangle of that area and aspect ratio at most
$6\cdot10^{-10}m$ suffices.
\end{theorem}

For this appendix only, set
\[
 p=1.1,\quad \beta=0.1,\quad d=0.9,\quad \kappa=0.02,\quad
 I_x=[\bar r_x+x^{-p},\bar r_x+(1+\kappa)x^{-p}].
\]
Here $D(x)=x^{-p}$ and $\eps(x)=x^{-\beta}$. We use the decreasing sequence $\bar r_x$ to decide which indices
are eligible. When we place the tiles we use their actual heights
$r_n$. The difference will enter the counting estimate twice, once
at each end of the range of contributing indices. For $n\ge m$ the two side lengths lie between
$(1-10^{-20})/n$ and $(1+10^{-20})/n$. Thus
\begin{equation}\label{eq:largerarea}
 (1-10^{-18})/i\le A_i\le (1+10^{-18})/i,\qquad i\ge m,
\end{equation}
which gives the aspect ratio assertion by the computation in
Corollary~\ref{cor:aspect}.

\begin{proposition}\label{prop:robust}
In Theorem~\ref{thm:robust} allow finitely many initial gaps
in addition to primary rectangles of total semiperimeter $S_0$.
Count the gaps toward the required area. With $H\le W$ their
short and long sides, assume $H\le1/m$, $W\le H^d$ and
$S_0+\sum H\le0.000025$. For integers $x\ge m$ assume
\begin{equation}\label{eq:robuststart}
 x^\beta F_0(x)=x^\beta\sum_{H\in I_x}W\le
 \begin{cases}
 0.0188&x<0.95m^p,\\
 0.0002&x\ge0.95m^p .
 \end{cases}
\end{equation}
Then the same packing conclusion holds.
\end{proposition}
Theorem~\ref{thm:robust} follows by taking no initial gaps.
For example, $W\le6H^{1/p}$ implies $W\le H^d$ here, since
$6m^{d-1/p}<1$. Thus the proposition also applies with this
shape bound, $S_0\le10^{-7}$ and $\sum H\le10^{-10}$.

We prove the proposition using the construction of
Sections~\ref{sec:schedule}--\ref{sec:finish} with the following estimates.

\subsection{A Schedule Using Nominal Heights}
Maintain $x^\beta(F_0+\fp+\fe)(x)\le0.0192$.
Use epochs of length $\lfloor10^{-5}U\rfloor$ and groups of length
$\lfloor10^{-4}z^d\rfloor$, shortened at the epoch boundary.
With $X'=1+10^{-9}$ the common windows satisfy
\[
          z\le s<n\le X'z,\qquad L_z\ge0.01989z^d.
\]
Indeed $z^{-\beta}\le10^{-10}$ and $1<nH\le1+2\cdot10^{-10}$
for $H\in I_n$. Every integer between $z+1.000101z^d$ and
$z+1.019999z^d$ qualifies. For the lower endpoint use
$s/z\le1+10^{-4}z^{-\beta}$. For the upper endpoint use
$n^{-\beta}\ge z^{-\beta}(1-2\beta z^{-\beta})$ and
$n\bar r_n\ge1-1/z$. For a single $s$ the same argument starts
at $s+1.000001s^d$ and ends at $s+1.019999s^d$.

Since $n^{-1.3}\le10^{-20}n^{-p}$ the width clearance satisfies
$0.999H^p\le H-w_n\le1.021H^p$. Thus \eqref{eq:k} gives
$k\le X'W/H$ and $0.999H^p\le e\le H+0.023WH^\beta\le1.023H$
when $W\le H^d$. We have $K_z\le(1+10^{-8})z\sum W$ and
$\gamma_n\ge1-(1+10^{-8})0.0192/0.01989>0.03$.
Use Lemma~\ref{lem:edf}, with at most $34$ more positions for a
released main job. In particular its dependence bound still holds.

For main rows choose $q=500$ and take
\begin{align*}
 L&=\lfloor0.0000398U^d\rfloor,\qquad E=\lceil10^{-7}U^d\rceil,\\
 H&=\bar r_b+(1+j\kappa/q)U^{-p}+\xi,\qquad |\xi|\le U^{-1.3}.
\end{align*}
Use the same $\xi$ for each row of a packet. The choice $\xi=0$
suffices, and the flexibility permits rational heights.
Use the shift and balancing of Section~\ref{sec:balance}.
Select a primary body of short side $w>2/U$ and keep the usual
reserve $0.999H^p$. No subdivision is needed, since
$w\le\sqrt{A_U}\le2/\sqrt U$. The first tile fits. Among the $E$
positions starting there, at least $0.03E-2$ are main and
$n+1\le1.000011U$. Their total width exceeds $2/\sqrt U$.
For the first tile $n$ that fails to fit, $n\ge b\ge U$ gives
\[
 w_n\le\bar r_b+U^{-1.3}<\bar r_b+U^{-p}-U^{-1.3}\le H,
\]
since $2U^{-1.3}/U^{-p}=2U^{-1/5}\le2\cdot10^{-20}$.
Thus $e<w_n+0.999H^p<1.2H$.
The nominal height difference is at most $(L+E)/U^2$. Thus
\[
 U^p g_n\in 1+j\kappa/q+[-10^{-16},0.00003991].
\]
Any two of these bands are separated by more than $10^{-8}$.

Use the splits of Section~\ref{sec:classicends}. Principal gaps have
$(1-10^{-16})n^{-p}\le g_n\le1.021n^{-p}<w_n$,
and $w_ng_n^{-d}\le2n^{-\beta^2}<1$. As $h_i\ge0.1998H^p$ and
$H\le X'/U$, we have
$H h_i^{-d}\le0.1998^{-d}(X'/m)^{\beta^2}<1$.
All new inverse heights exceed $1.04U$ since $h_i\le0.96H$.
The schedule through $1.01U$ is stable, and every position used
is below $1.00002U$. A main row crosses at most one epoch boundary.

\subsection{Counting with Errors in Both Dimensions}
All principal gaps have $g_n\le1.021m^{-p}$, giving $\fp(x)=0$
for $x<0.95m^p$. Otherwise write
\[
 \ell=|I_x|=\kappa x^{-p},\qquad S=x^{1/p}>0.9m,\qquad
 a=0.999999,\qquad B_*=1.0183 .
\]
For each contributing tile take $T=z$ in an inherited row and $T=U$
in a main row. Then $0.9999999\le T^pg_n\le1.020001$ and
$1<xg_n<X'$. Consequently $T\ge aS$ and all charged positions
of Section~\ref{sec:count} lie in $[aS,B_*S]$. This includes
the groups in $P_U$, by
\[
 \frac{(0.9999999/X')^{1/p}}{X'}>a,\qquad
 1.020001^{1/p}\cdot1.00001 X'<B_* .
\]
For a main epoch $U/x\le1.021U^{-\beta}$, so
$U^p\ell\le\kappa(1.021m^{-\beta})^p<10^{-8}$.
Thus only one band can contribute.

In the absence of perturbations, the range of gap heights would
directly bound the distance between contributing indices. We now
allow for the error in each of the two extreme tiles.
Let $i<i'$ be the extreme contributing indices in a group or packet. By ordering the rows by height, or by using equal heights
within the packet, we obtain
\[
 \bar r_i-\bar r_{i'}\le g_{i'}-g_i+2T^{-1.3}
                   \le\ell+2T^{-1.3}.
\]
Here $T^{-1.3}x^p\le a^{-p^2}T^{p^2-1.3}<2\cdot10^{-9}$.
As $i'+1\le1.000011T$, the distance is at most $1.0001 T^2\ell$.
Also $T^2\ell\ge\kappa a^{p^2}T^{2-p^2}>10^{76}$. Applying
Lemma~\ref{lem:edf} to the inclusive interval and using
$w_n\le(1+10^{-20})/T$, the respective width bounds are
\begin{align*}
 \text{one group}&\quad
 1.0002\ell z a_z+3/z
 \le50.3\ell\sum_{n\in\DD_z}n^\beta+3/z,\\
 \text{one epoch of main rows}&\quad
 1.0002 U\ell\left(B_U+10^{-70}Q_U\right).
\end{align*}
The second line absorbs at most four units of counting error per
packet. Since $L\ge0.00003979U^d$ and $E/L<0.003$,
\eqref{eq:shift}--\eqref{eq:loads} give a charge per main
position of at most $1.0002/(500\cdot0.00003979)<50.3$ in units
$\ell n^\beta$. The first occurrence of a group in $P_U$ costs
at most $1.0002\cdot1.003 X'/(500\cdot0.01989)<0.102$ per group
position. Repeats and the constant terms cost at most $2U\ell$
per epoch. Including the $Q_U$ term, disjointness bounds the leading
charge by $\max(50.3,50.3+0.102)+10^{-70}\cdot50.3<50.5$.

There are fewer than $10^5$ relevant epochs, including the epochs
of contributing groups. They lie in $[0.99S,1.02S]$ and have
length at least $0.000009S$. There are fewer than $10^5 S^\beta$
full groups since each has length at least $0.00009 S^d$,
and at most one shortened group per epoch. Consequently
\[
 x^\beta\left(\sum_U 2U\ell+\sum_z3/z\right)
 \le 10^5\left(2.04\kappa S^{-\beta}
            +\frac6a S^{p\beta-d}\right)<0.00001.
\]
Integration as in \eqref{eq:lead} now yields
\[
 x^\beta\fp(x)\le
 \frac{50.5\kappa}{p}\big((B_*+1/S)^p-a^p\big)+0.00001<0.0186 .
\]

\subsection{Completion and Effective Coordinates}
The sum of root heights is at most
$0.000025+1.021(m^{-p}+m^{-\beta}/\beta)<0.000026$.
The same integer table as in Section~\ref{sec:classicends} applies
because child tiles have width at least $0.999$ times the child
height, $e\le1.2H$ and the split interval is unchanged.
In the grid of that section forbid mass above $0.00028/101$
and maintain the bound $0.00029/101$. The coordinate is at least
$5000$ at all candidates. The excluded length is at most
$1.011\cdot2.52\cdot0.000026/0.00028<0.26$. Both new masses
together are at most $2\cdot0.1998^{-\beta}(X'/m)^{1-p\beta}
<0.00001/101$. The image of $I_x$ has length at most $\kappa\beta$,
so the same $101$ cells suffice. Thus $x^\beta\fe(x)<0.0003$.
Adding \eqref{eq:robuststart} and the principal estimate restores
the bound $0.0192$ throughout the construction.

It remains to show that a primary rectangle is available for each
main cut. We bound the area in waiting gaps by summing over eligible
indices. The estimate for a single height gives
$\sum_{H\in I_i} i^{-1-d}\ge0.01999H$ using only $i>1/H$.
As in \eqref{eq:area}, the waiting area before a main cut is at most
$0.0192(V^{-1}+V^{-2})/0.01999$. Using \eqref{eq:largerarea}
for the untouched tail from $\lceil1.00002U\rceil$ leaves primary
area greater than $0.03/U$. Thus a short side exceeds $2/U$.
The induction of Section~\ref{sec:finish} proves
Proposition~\ref{prop:robust}.

In the construction of Proposition~\ref{prop:robust}, suppose the
side lengths of the tiles and starting regions are algebraic and
given by an effective enumeration. For any specified tile we can
then find its container and its coordinates relative to a corner
and the sides of that container in finitely many steps. At each cut the
search for a suitable primary rectangle terminates by the area
estimate above. Lemma~\ref{lem:edf} requires only finitely many
groups and weights to determine the relevant part of the schedule.
Cell membership, comparisons and floors use algebraic numbers,
and a rational split can be found by enumeration. For rational
tiles and containers choose the common packet height rational
within the allowed error. All cuts are then rational, so the
coordinates relative to a container corner are rational as well.

\begin{corollary}\label{cor:necessary}
For the reciprocal tail, if a decomposition satisfying
Proposition~\ref{prop:robust} has $S_0\le10^{-7}$, some primary
rectangle has short side greater than $590\,000/m$.
\end{corollary}
\begin{proof}
By the same single-height estimate and \eqref{eq:robuststart},
initial gap area is at most
$0.0188(m^{-1}+m^{-2})/0.01999<0.941/m$.
The primary area exceeds $0.059/m$. If all short sides were at most
$590\,000/m$, it would be at most $590\,000 S_0/m\le0.059/m$.
\end{proof}

\begingroup
\fontsize{9.6}{11}\selectfont

\endgroup

\medskip
\noindent\small\textbf{AI disclosure.} The mathematical arguments, computational methods, and manuscript were primarily produced by GPT-6.3 Astra. Junru Li selected the research topic, provided the prompts, and requested further investigations.
\end{document}